\PassOptionsToPackage{numbers,sort&compress}{natbib}
\documentclass[aps,pra,a4paper,onecolumn,notitlepage,nofootinbib,superscriptaddress,floatfix,10pt]{revtex4-2}

\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\usepackage{needspace}
\usepackage{microtype}
\definecolor{qftblue}{HTML}{08519C}
\definecolor{qftcite}{HTML}{006B5E}
\definecolor{qfturl}{HTML}{694399}
\definecolor{qftdisclosure}{HTML}{28235C}
\definecolor{qftdisclosureheading}{HTML}{4935F5}

\usepackage[pdfpagelabels,setpagesize]{hyperref}
\hypersetup{
 colorlinks=true,
 linkcolor=qftblue,
 citecolor=qftcite,
 urlcolor=qfturl,
 pdftitle={Optimal Approximate Quantum Fourier Transform},
 pdfauthor={Antonio Anna Mele, Jens Eisert, and Lennart Bittel},
 pdfsubject={Optimal gate complexity of unitary quantum Fourier transforms at arbitrary precision}
}
\usepackage{bookmark}
\usepackage[nameinlink,noabbrev]{cleveref}
\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}

\tikzset{
 qft wire/.style={line width=0.55pt},
 qft classical/.style={densely dashed,-{Latex[length=1.4mm]},line width=0.5pt},
 qft gate/.style={draw,fill=white,minimum height=0.48cm,inner sep=2.5pt},
 qft stage/.style={font=\small\bfseries,align=center},
 qft blue/.style={draw=blue!55!black,fill=blue!3,rounded corners=2pt},
 qft orange/.style={draw=orange!65!black,fill=orange!7,rounded corners=2pt},
 qft green/.style={draw=green!40!black,fill=green!4,rounded corners=2pt}
}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}\newtheorem{lemma}[lemma]{Lemma}\aliascntresetthe{lemma}
\crefname{lemma}{Lemma}{Lemmas}\Crefname{lemma}{Lemma}{Lemmas}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\braket}[1]{\langle #1\rangle}
\newcommand{\ketp}{\ket{+}}
\newcommand{\CNOT}{\mathrm{CNOT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\e}{\mathrm e}
\newcommand{\Z}{\mathbb Z}
\newcommand{\op}{\mathrm{op}}
\newcommand{\deq}{\coloneqq}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\id}{\mathbf 1}
\newcommand{\dT}[1]{\left\|#1\right\|_{\T}}
\newcommand{\prep}[1]{p_{\mathrm{prep}}(#1)}
\newcommand{\ketf}[2]{\ket{f^{(#1)}_{#2}}}
\newcommand{\block}[1]{[#1]_0}
\newcommand{\appref}[1]{Appendix~\ref{#1}}
\newcommand{\partproof}[2]{\Needspace{4\baselineskip}\subsection{#1}\label{#2}}
\newcommand{\rate}{2^{-\Omega(P)}}
\newcommand{\soft}{\widetilde O}
\newcommand{\para}[1]{\par\addvspace{2pt}\noindent\textbf{#1.}\enspace\ignorespaces}
\colorlet{ink}{black!87}
\colorlet{accent}{qftblue}
\colorlet{teal}{qftcite}

\begin{document}
\pagestyle{plain}
\raggedbottom
\setlength{\emergencystretch}{1.2em}
\clubpenalty=5000
\widowpenalty=5000
\displaywidowpenalty=5000

\title{Optimal Approximate Quantum Fourier Transform}
\author{Antonio Anna Mele}
\affiliation{Dahlem Center for Complex Quantum Systems, Freie Universit\"at Berlin, 14195 Berlin, Germany}
\author{Jens Eisert}
\affiliation{Dahlem Center for Complex Quantum Systems, Freie Universit\"at Berlin, 14195 Berlin, Germany}
\author{Lennart Bittel}
\affiliation{Dahlem Center for Complex Quantum Systems, Freie Universit\"at Berlin, 14195 Berlin, Germany}
\date{\today}

% Keep the contributor label separate from the names in the metadata.
\makeatletter
\appdef\frontmatter@authorformat{\textit{Contributed by}\enspace}
\def\frontmatter@preabstractspace{9pt}
\def\frontmatter@abstractwidth{444pt}
\newcommand{\disclosurewidth}{\frontmatter@abstractwidth}
\makeatother

\begin{abstract}
\normalsize
\noindent\textbf{Abstract.}
We show that the $n$-qubit quantum Fourier transform can be approximated
to diamond-norm error $\eps$ by a unitary circuit over $\{H,T,\CNOT\}$ of
optimal size $\Theta(n+\log(1/\eps))$ and optimal depth
$\Theta\bigl(\log(n+\log(1/\eps))\bigr)$.
\end{abstract}
\maketitle

\vspace*{-8pt}
\noindent\makebox[\linewidth][c]{%
\begin{minipage}{\disclosurewidth}
{\color{black!32}\hrule height .35pt}
\vspace{6pt}
\footnotesize\color{qftdisclosure}
\setlength{\parskip}{4pt}
\noindent\textcolor{qftdisclosureheading}{\textit{AI disclosure.}}
In December 2026, we gave GPT-6.3 Astra a draft of our companion
paper~\cite{adaptive} and asked for a linear-size unitary QFT with exponentially
small error. The model found the initial construction. We asked AI to
simplify it, derive the depth bounds and write this manuscript, including
the proofs, in the style of the draft we had edited ourselves.\par
\noindent\textcolor{qftdisclosureheading}{\textit{Human understanding assessment.}}
We have not reviewed this manuscript.
We asked the model to explain how the new construction works,
but we have not checked the proofs.\par
\noindent\textcolor{qftdisclosureheading}{\textit{Formal verification.}}
We asked GPT-6.3 Astra to verify our gate and depth complexity results in Lean~4.
The Lean files are available in our
\href{https://github.com/AntMele/linear-qft/tree/main/hexagon-v2}{GitHub repository}.\par
\noindent\textcolor{qftdisclosureheading}{\textit{Companion manuscript.}}
In Ref.~\cite{adaptive} we present the linear-size adaptive QFT with
inverse-polynomial error that GPT-6 Astra found on October~10, 2026.
We worked through that proof, simplified the construction and curated
the exposition.\par
\end{minipage}}\par

\section{Introduction}\label{sec:main}
The $n$-qubit quantum Fourier transform (QFT) and the corresponding channel are given by
\begin{equation}\label{eq:qft}
 F_{2^n}\ket{x}\deq 2^{-n/2}
 \sum_{y=0}^{2^n-1}e^{2\pi ixy/2^n}\ket y,
 \qquad \mathcal F_n(\rho)\deq F_{2^n}\rho F_{2^n}^\dagger ,
\end{equation}
where $0\le x<2^n$ and $\rho$ is an $n$-qubit state. We count gates
in unitary Clifford+$T$ circuits over $\{H,T,\CNOT\}$. Here $H$ is the Hadamard
gate, $T\deq\operatorname{diag}(1,e^{i\pi/4})$ and a CNOT can act on any
pair of qubits. Gates in the same layer act on disjoint qubits.
A diamond-norm error of at most $\eps$ changes the probability of any
measurement event by at most $\eps/2$, even with a reference system.
\begin{center}
\emph{What are the optimal gate count and depth for approximating the QFT
to diamond-norm error $\eps$?}
\end{center}
In this work, we show that even for $\eps=2^{-n}$ we can attain linear size
and logarithmic depth simultaneously. More generally, we determine both
optima as functions of $n$ and $\eps$.

\begin{theorem}[Optimal gate count and depth]\label{thm:main}
Let $0<\eps<1$. For $n\ge4$, the minimum gate count and depth of a unitary
circuit over $\{H,T,\CNOT\}$ that approximates the $n$-qubit QFT to
diamond-norm error at most $\eps$ are, respectively,
\begin{equation}\label{eq:size}
 \Theta\bigl(n+\log(1/\eps)\bigr)
 \qquad\text{and}\qquad
 \Theta\bigl(\log(n+\log(1/\eps))\bigr).
\end{equation}
We attain both bounds simultaneously using $O(n+\log(1/\eps))$
auxiliary qubits. Alternatively, we attain the same gate count with
$O(\log(2n/\eps))$ auxiliary qubits in depth $O(n+\log(1/\eps))$.

Both circuits work for all $n\ge1$. Let $J$ append the auxiliary qubits
in $\ket0$ and let $\widetilde{\mathcal F}_n$ apply either circuit $U$
and discard these qubits. Then
\begin{equation}\label{eq:guarantee}
 \|\widetilde{\mathcal F}_n-\mathcal F_n\|_\diamond\le\eps,
 \qquad
 \|UJ-JF_{2^n}\|_{\op}\le\eps/2 .
\end{equation}
Given $n$ and $\lceil\log(1/\eps)\rceil$, we can generate either gate list
deterministically in $\soft(n+\log(1/\eps))$ classical bit operations.
The same bounds hold for the controlled QFT.
\end{theorem}
All logarithms are to base two and $\soft$ suppresses polylogarithmic factors.
The lower bounds allow arbitrarily many auxiliary qubits initialized to $\ket0$.
For $\log(1/\eps)=O(n)$, linear size and logarithmic depth remain optimal
even with arbitrary two-qubit gates and free one-qubit gates (\appref{app:lower}).

We next allow measurements and classical feedforward and count only
the $T$ gates. Since their number can depend on the measurement
outcomes, we minimize the expected count in the worst case over inputs.

\begin{theorem}[Optimal expected $T$-count]\label{thm:tcount}
For $n\ge4$ and $0<\eps<1$, the optimal expected $T$-count of an adaptive
Clifford+$T$ circuit approximating the QFT to diamond-norm error $\eps$
is $\Theta(n+\log(1/\eps))$. The lower bound holds even on average over
uniformly random basis inputs.
\end{theorem}
We prove Theorem~\ref{thm:main} in Section~\ref{sec:block} and
Theorem~\ref{thm:tcount} in \appref{app:tcount}, where we specify the adaptive model.

\section{Related works}\label{sec:related}

\para{Omitting small rotations}
The usual circuit for the exact QFT contains $n$ Hadamards and
$n(n-1)/2$ controlled phase rotations, followed by a reversal of the qubits.
Coppersmith~\cite{Cop94} observed that we can omit the smallest rotations.
For each qubit, the rotations coupling it to later qubits have angles
$2\pi/2^j$ with $j=2,3,\ldots$. For $1\le b\le n$, those with $j>b$
sum to at most $2\pi\,2^{-b}$. Omitting them gives operator-norm error
at most $2\pi n\,2^{-b}$ and diamond-norm error at most twice as large.
Taking $b=\min\{n,\lceil\log(4\pi n/\eps)\rceil\}$ thus gives
$O(n\log(n/\eps))$ gates if each retained rotation counts as one gate.

\para{Depth and auxiliary qubits}
Cleve and Watrous~\cite[Theorems~1 and~4]{cw} achieved the same gate
count in depth $O(\log n+\log\log(2/\eps))$ and proved an
$\Omega(\log n)$ depth lower bound for sufficiently small constant error.
For inverse-polynomial error, Hales~\cite{Hales02} reduced the number of
auxiliary qubits to $O(n)$ at logarithmic depth.
Kahanamoku-Meyer et al.~\cite{km} showed that at this depth we can
dispense with auxiliary qubits if we average the squared Euclidean error
over the inputs in any orthonormal basis. They also gave a randomized
circuit with $O(n/\log n)$ auxiliary qubits and inverse-polynomial
diamond-norm error~\cite[Sec.~2.1 and Theorem~4]{km}.
Our parallel circuit achieves logarithmic depth with $O(n)$ gates
even for $\eps=2^{-n}$, when the cutoff above retains all rotations.

\para{Gate count and classical preprocessing}
Cleve and Watrous~\cite{cw} implemented the phase coupling between
two blocks by multiplying the integers they represent.
Ahokas, Cleve and Hales~\cite{ACH03} observed that for inverse-polynomial
error it suffices to multiply their $O(\log n)$ leading bits.
Using fast multiplication, Kayal et al.~\cite{KMPS26} obtained
$O(n\log\log n)$ gates at this accuracy, counting exact rotations
as single gates. For any fixed $\delta>0$, Zhou~\cite[Theorem~1]{zhou}
gave a polynomial-time algorithm for generating a unitary Clifford+$T$
circuit of size $O_\delta(n(\log\log n)^{1/2+\delta})$.
For constant error, Zhou left open whether a polynomial-time algorithm
can generate such a circuit with only $O(n)$ gates~\cite[p.~10]{zhou}.
By Theorem~\ref{thm:main}, we can generate the entire gate list
deterministically in $\soft(n)$ bit operations even when $\eps=2^{-n}$.

\para{Exact synthesis of a truncation}
Dong and Fan~\cite[Theorem~1.2]{DF26} proved that, under the
variable-count version of the weak counting exponential time hypothesis,
synthesizing the unitary with cutoff $b$ \emph{exactly} requires
$\Omega(n\sqrt{\log b})$ two-qubit gates, even with free one-qubit gates.
For $b=n$ this applies to the exact QFT, and already for
$b=\Theta(\log n)$ the bound is superlinear.
In our problem we prescribe only the accuracy, leaving us free to
choose the approximating unitary. In Section~\ref{sec:block} we use
this freedom to approximate the individual block transforms as well.

\para{Measurements and $T$ gates}
For inverse-polynomial error, Nam, Su and Maslov~\cite{NSM20} used
measurements and a reusable phase gradient state to achieve
$O(n\log n)$ $T$ gates. Park and Ahn~\cite{PA25} reduced the leading
constant. In our companion paper~\cite{adaptive}, we prepare and
jointly correct small Fourier Choi states using $O(n)$ elementary quantum
operations and $O(\log^2 n)$ auxiliary qubits at the same accuracy.
The adaptive circuit retains its linear gate count after compilation
into Clifford+$T$~\cite{adaptive,ztk}.
Here we correct the phases coherently. By Theorem~\ref{thm:tcount},
even an adaptive circuit needs $\Omega(n+\log(1/\eps))$ $T$ gates
in expectation.

\section{Two implementations of the QFT}\label{sec:block}
Both circuits use the same subroutine to transform overlapping pairs of
short words in parallel. Applying it once to the whole input minimizes
depth. Applying it to successive blocks lets us reuse the auxiliary qubits.

Write $\e(t)\deq e^{2\pi i t}$ and $\ketp=(\ket0+\ket1)/\sqrt2$.
We say that $U$ implements $V$ with \emph{joint error} $\eta$ if
$\|UJ-JV\|_{\op}\le\eta$, where $J$ appends the auxiliary qubits in
$\ket0$. This also fixes the global phase, as required for the controlled QFT.

\begin{lemma}[QFT on one block]\label{lem:accurate}
For every sufficiently large power of two $P$, we can implement $F_{2^P}$
with joint error $2^{-\Omega(P)}$ using $O(P)$ gates, $O(P)$ auxiliary
qubits and $O(\log P)$ depth. We can generate the circuit deterministically
in polynomial time.
\end{lemma}

We prove Lemma~\ref{lem:accurate} in Sections~\ref{sec:parallel}
and~\ref{sec:accurate}. In \appref{a:fast}--\ref{a:loss} we modify the
subroutine to reduce the preprocessing time to $\soft(P)$.
For $1\le a\le P$ we can pad an $a$-qubit input on the right with zeros, since
$F_{2^P}\ket{2^{P-a}x}=\ketp^{\otimes(P-a)}\otimes F_{2^a}\ket{x}$.
We erase the extra $\ketp$ states with Hadamards and permute the wires.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
To minimize depth, round a sufficiently large multiple of
$n+\lceil\log(1/\eps)\rceil$ up to a power of two $P$. One call to
Lemma~\ref{lem:accurate} then gives joint error at most $\eps/2$
in depth $O(\log(n+\log(1/\eps)))$.

\para{Reusing the auxiliary qubits}
To apply the same subroutine to smaller blocks, we first split the exact
QFT between the first $a$ qubits and the remaining $c$ qubits. Write
$F^{(a)}\deq F_{2^a}$ and let $\Pi$ exchange the output registers. Then
\begin{equation}\label{eq:split}
 F^{(a+c)}=\Pi(I\otimes F^{(c)})D_{a,c}(F^{(a)}\otimes I),
 \qquad D_{a,c}\ket{u,v}\deq\e(uv/2^{a+c})\ket{u,v}.
\end{equation}
Indeed, for input $2^c x+v$ and output $2^a y+u$, Eq.~\eqref{eq:qft} gives
\[
 \bra{2^a y+u}F^{(a+c)}\ket{2^c x+v}
 =2^{-(a+c)/2}\e\left(\frac{xu}{2^a}+\frac{uv}{2^{a+c}}+\frac{vy}{2^c}\right).
\]
The integer $xy$ drops out, leaving the two Fourier phases and the coupling between them.

Round a sufficiently large multiple of $\log(2n)+\lceil\log(1/\eps)\rceil$
up to a power of two $w$. Append zeros on the right to form $L=\lceil n/w\rceil$
blocks of $w$ qubits. Iterating Eq.~\eqref{eq:split} couples each transformed
block to all later blocks. As in Ref.~\cite{adaptive}, we retain only the
coupling to the next block (Figure~\ref{fig:serial}). Each transform and
its following coupling together require just two calls, since Eq.~\eqref{eq:split} gives
\[
 D_{w,w}(F^{(w)}\otimes I)=(I\otimes F^{(w)\dagger})\Pi^\dagger F^{(2w)} .
\]

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.38cm,y=.61cm,font=\small,
 f/.style={qft blue,minimum height=5mm,minimum width=9mm},
 d/.style={qft green,minimum height=10.4mm,minimum width=10.1mm}]
\foreach \i in {1,2,3,4}{
 \draw[ink!76] (0,-\i) node[left] {$A_{\i}$} -- (7.85,-\i);
 \node[f] at (2*\i-1.25,-\i){$\widehat F_{\i}$};
}
\foreach \i/\j in {1/2,2/3,3/4}{
 \node[d] at (2*\i-.25,-\i-.5){$\widehat D_{\i\j}$};}
\draw[ink!76] (7.85,-1)--(8.15,-1) (7.85,-2)--(8.15,-2) (7.85,-3)--(8.15,-3) (7.85,-4)--(8.15,-4);
\node[draw=ink!75,fill=ink!3,minimum height=22.5mm,minimum width=17mm,align=center] at (8.55,-2.5) {Reverse\\blocks};
\foreach \i/\j in {1/4,2/3,3/2,4/1}{
 \draw[ink!76] (9.17,-\i)--(9.54,-\i) node[right] {$A_{\j}$};}
\end{tikzpicture}
\caption{\textbf{Four successive blocks.} $\widehat F_i$ transforms block $A_i$
and $\widehat D_{ij}$ applies $D_{w,w}$ of Eq.~\eqref{eq:split} to $A_i,A_j$.
We reverse the block order, preserving the bit order within each block.}\label{fig:serial}
\end{figure}

\para{Approximation error}
Let $V_w$ denote this circuit with exact transforms, including the final
reversal and erasure of the padding. Let $U$ use Lemma~\ref{lem:accurate}
with $P=2w$ and joint error $\eta=2^{-\Omega(w)}$ per call. Then
\begin{equation}\label{eq:err}
\begin{aligned}
 \|\widetilde{\mathcal F}_n-\mathcal F_n\|_\diamond
 &\le2\|UJ-JF_{2^n}\|_{\op}\\
 &\le2\big(\|(U-V_w)J\|_{\op}+\|V_wJ-JF_{2^n}\|_{\op}\big)\\
 &\le2\big((2L-1)\eta+(L-1)2\pi\,2^{-w}\big)\le\eps .
\end{aligned}
\end{equation}
In the first line we compare the two isometries, allowing a reference
system (\appref{a:tools}). In the second we separate the implementation
and truncation errors. For the last line we count two calls per pair
and one for the final block. Their errors add even for inverses and
reused auxiliary qubits (\appref{a:tools}). Truncating $v/2^c$ to its first
$w$ bits changes the angle $2\pi(u/2^w)(v/2^c)$ by at most $2\pi\,2^{-w}$,
which also bounds the operator error since $|e^{it}-1|\le |t|$.

\para{Cost}
The $O(L)$ calls reuse $O(w)$ auxiliary qubits and take $O(Lw)$ gates
in total, so the depth is also $O(Lw)$. Generating each call takes
$\soft(w)$ bit operations, giving the claimed bounds since $Lw\le n+w$.
For inverse-polynomial error we generate one $O(\log n)$-qubit circuit
and reuse its gate list at different wire offsets. Writing the $O(n)$
instructions of $O(\log n)$ bits each takes $O(n\log n)$ bit operations,
or $O(n)$ time on a word RAM with $\Theta(\log n)$-bit words.
Controlling either circuit preserves the bounds (\appref{a:tools}).
We prove optimality in \appref{app:lower}.
\end{proof}

\section{Transforming overlapping words}\label{sec:parallel}
In Figure~\ref{fig:serial} each block waits for the preceding one.
To prove Lemma~\ref{lem:accurate}, we instead include the next word
in each transform. This lets us run all transforms in parallel,
provided we can combine the overlapping outputs and erase the extra registers.

\para{The circuit}
Let $q$ be the smallest power of two at least $C\log P$ for a sufficiently
large constant $C\ge1024$. Divide the $P$-bit input $x$ into $g=P/q$
words $x_1,\ldots,x_g$ of $q$ bits, most significant first. Put $M=2^q$ and $W=M^{7/8}$.
For $i<g$ we prepare an offset register $d_i$ in the state
$\ket\chi=W^{-1/2}\sum_{d=0}^{W-1}\ket d$.
We reversibly replace $(x,d)$ by
\[
 s_i=(Mx_i+x_{i+1}+d_i)\bmod M^2,\qquad s_g=x_g.
\]
For $i<g$ the term $Mx_i+x_{i+1}$ is the concatenation of two adjacent words.
We apply $F_{M^2}$ to each $s_i$ for $i<g$ and $F_M$ to $s_g$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.77cm,font=\small,
 f/.style={qft blue,minimum height=5mm,minimum width=20mm},
 h/.style={qft green,minimum height=5mm,minimum width=25mm}]
\foreach \i/\j in {1/2,2/3}{
 \draw[ink,->] (0,-\i) node[left] {$x_\i,d_\i$} --(2.1,-\i);
 \node[h] at (3.4,-\i){add $x_\j$};
 \draw[ink,->] (4.65,-\i) -- node[above,pos=.48]{$s_\i$}(6.55,-\i);
 \node[f] at (7.55,-\i){$F_{M^2}$};
 \draw[ink,->] (8.55,-\i)--(9.3,-\i) node[right]{$z_\i=w_\i+M k_\i$};
 \draw[teal,->] (.52,-\j) --(1.47,-\i-.18) -- (2.12,-\i-.18);
 \fill[teal] (.52,-\j) circle (1.55pt);
}
\draw[ink,->] (0,-3) node[left] {$x_3$} -- (4.65,-3) -- node[above,pos=.48]{$s_3$} (6.55,-3);
\node[f] at (7.55,-3){$F_M$};
\draw[ink,->] (8.55,-3)--(9.3,-3) node[right]{$z_3=w_3$};
\end{tikzpicture}
\caption{\textbf{Overlapping words.} We use the original values of $x_2,x_3$ in both additions. The three QFTs act on disjoint registers.}\label{fig:parallel}
\end{figure}

For $i<g$, write the output as $z_i=w_i+Mk_i$, where $w_i$ holds the low
$q$ bits and $k_i$ the high $q$ bits, read as a signed integer in
$[-M/2,M/2)$. Put $z_g=w_g$ for the last output. We keep the $k_i$ and set
\begin{equation}\label{eq:y}
 y=\left(\sum_{i=1}^g z_i M^{i-1}\right)\bmod M^g .
\end{equation}
For fixed $k$ this adds a known integer to $w_g\cdots w_1$ in base $M$.
The input map is also reversible. Knowing $x_g$ lets us undo the last
addition, recover $x_{g-1}$ and continue. A tree computes all the
carries in parallel (\appref{a:tools}).

\para{The missing phase}
Let $A$ denote the circuit from $(x,d)$ to $(y,k)$, including both
changes of variables. We want to implement
$V=F_{2^P}\otimes F_M^{\otimes(g-1)}$, since this would leave each extra
register in the known state $F_M\ket\chi$, independent of the input.
Since the entries of $V$ and $A$ have the same modulus, we need only correct their phases.

Let $\beta_i=\sum_{j=i+2}^g x_j/M^{j-i-1}$ denote the fraction of $x$
following word $x_{i+1}$. In Figure~\ref{fig:parallel}, for example,
$\beta_1=x_3/M$ and $\beta_2=0$. We obtain
\begin{equation}\label{eq:phase}
\begin{aligned}
 \frac{\bra{y,k}V\ket{x,d}}{\bra{y,k}A\ket{x,d}}
 &=\e\left(\frac{xy}{M^g}+\sum_{i<g}\frac{d_i k_i}{M}
             -\frac{s_g z_g}{M}-\sum_{i<g}\frac{s_i z_i}{M^2}\right)\\
 &=\e\left(\sum_{i<g}\left(\frac{(\beta_i-d_i)z_i}{M^2}
                              +\frac{d_i k_i}{M}\right)\right)\\
 &=\e\left(\sum_{i<g}\left(\frac{w_i(\beta_i-d_i)}{M^2}
                              +\frac{k_i\beta_i}{M}\right)\right)
 = \e(R).
\end{aligned}
\end{equation}
In the first line we divide the two Fourier amplitudes. In the second
we substitute Eq.~\eqref{eq:y}. The term with $z_g$ cancels, and for
$i<g$ the fractional part of $x/M^{g-i+1}$ is
$(Mx_i+x_{i+1}+\beta_i)/M^2$. In the last line we substitute $z_i=w_i+Mk_i$,
so the terms in $d_i k_i$ cancel. We denote the remaining sum by $R$.

\para{Why we add the offsets}
With all offsets set to zero, each $k_i$ would be uniform under $V$
and $k_i\beta_i/M$ could be of constant order. Preparing $\ket\chi$
concentrates the output on small $|k_i|$.
For $|k_i|<W$ both terms in parentheses have magnitude at most
$W/M=M^{-1/8}$, since $d_i<W$ and $0\le\beta_i<1$.
For one offset, the probability of falling outside this range under $V$ is
\begin{equation}\label{eq:tail}
 \Delta=\frac{1}{MW}\sum_{|k|\ge W}
 \left|\sum_{d=0}^{W-1}\e(kd/M)\right|^2
 \le\frac{M^2}{4W^3}=\frac14 M^{-5/8},
\end{equation}
where the geometric sum has modulus at most $M/(2|k|)$.
We will correct the phase on $|k_i|<W$ and recover the amplitude
lost by imposing this restriction.

\section{Correcting the phases together}\label{sec:accurate}
We first show how to implement all the short transforms in
Figure~\ref{fig:parallel} by checking their Fourier labels together.

\begin{lemma}[Short transforms]\label{lem:short}
For $1\le a\le 2q$ we can apply $F_{2^a}$ to $O(P/q)$ words in parallel
or apply the phase $\e(\sum_i x_i y_i/2^a)$ to as many pairs of words.
Each circuit has joint error $\rate$ for the whole batch, uses $O(P)$ gates
and auxiliary qubits in depth $O(\log P)$ and can be generated in polynomial time.
\end{lemma}

We give the idea here and the proof in \appref{a:batch}--\ref{a:binary}.

\para{From phases to transforms}
For $m=2^a$, we call $x$ the \emph{label} of the Fourier state $F_m\ket x$.
Subtracting $y$ modulo $m$ from this state gives the phase we need,
\[
 S_y F_m\ket x=\frac1{\sqrt m}\sum_{z<m}\e(xz/m)\ket{z-y\bmod m}
 =\e(xy/m) F_m\ket x .
\]
Conversely, applying this phase to a uniform superposition of $y$
prepares $F_m\ket x$. To erase the old input $x$, we read the label
coherently, XOR it into the input and undo the readout (Figure~\ref{fig:erase}).

\para{Checking a batch}
With $O(\log P)$ gates per word we can prepare a Fourier state to
inverse-polynomial accuracy (\appref{a:width}). To detect even one
wrong label among $K=\Theta(P/q)$ words, we compare $2K$ sums of the
actual labels modulo $m$ with the same sums of the intended labels.
We choose the sums so that $O(K)$ additions suffice and a change in
any nonempty set of labels changes at least $\delta K$ sums for a
constant $\delta>0$ (\appref{a:graph}). We accept if fewer than $\delta K/2$
comparisons disagree. For fixed labels the comparisons err independently
with probability at most $P^{-100}$ each (\appref{a:batch} and~\ref{a:width}), so
\[
 \Pr[\text{wrong decision}]\le\Pr[\text{at least }\delta K/2\text{ faulty comparisons}]
 \le 2^{2K}(P^{-100})^{\delta K/2}=\rate .
\]

\para{Why we check twice}
We flag rejection and undo the tests without measuring. We track the
component in which all auxiliary qubits return to zero, given by the
\emph{zero block} $\block U\deq J^\dagger UJ$ of a circuit $U$.

Consider one pair of words and ideal checks. We prepare an approximation
to $F_m\ket x$, subtract $y$, check for label $x$ and clean auxiliary qubits, then undo the preparation
(Figure~\ref{fig:twice}). The zero block is $\e(xy/m)\prep x$, where the probability
$\prep x$ of passing this check can still depend on $x$.

Now run the first circuit on a uniform superposition of labels $u$ in
place of $x$. Its overlap with $F_m\ket y$ and clean auxiliary qubits is
\[
 \frac1m\sum_{u<m}\e(-uy/m)\,\e(uy/m)\prep u
 =\frac1m\sum_{u<m}\prep u\deq\mu .
\]
The phases cancel. We subtract $x$, check for label $y$ and clean
auxiliary qubits, then undo this preparation. This gives $\mu^2\e(xy/m)$
since the overlap enters twice. For $K$ pairs we remove the common
factor $\mu^{2K}$ by amplification, computing $\mu$ by simulating one word.

\para{The correction}
We now finish the proof of Lemma~\ref{lem:accurate}. Assume the short
transforms are ideal and flag rejection if any $|k_i|\ge W$. For the remaining outputs, the bound on $R$ gives only
inverse-polynomial accuracy.
To apply $\e(R)$, we expand the exponential in powers of $R$, write
the words in binary and choose a monomial in superposition.
For example, a product of two bits in $w_i d_i$ requires testing a bit of
$d_i$ before $A$ and a bit of $w_i$ at the output of the short transform. Thus all terms share one
call to $A$ (Figure~\ref{fig:term}). We reserve probability $7/8$ for
the constant term. Since $W/M\le P^{-128}$, the remaining $1/8$ suffices
for all other terms, including the choice of which bits to test.
This gives the corrected matrix times $7/8$ in the zero block with
operator error $\rate$ (\appref{a:small}).

\para{Erasing the offsets}
Write $F=F_{2^P}$ and let $\Pi_W$ project onto the frequencies $|k|<W$.
We apply $F_M^\dagger$ to each $k_i$ and undo the preparation of each
$\ket\chi$. Up to the preceding error, the zero block is
\begin{equation}\label{eq:erase}
 \frac78 F\big(\bra\chi F_M^\dagger\Pi_W F_M\ket\chi\big)^{g-1}
 =\frac78(1-\Delta)^{g-1}F .
\end{equation}
Each offset contributes the same overlap, namely the retained probability in Eq.~\eqref{eq:tail}.

\para{Returning the auxiliary qubits to zero}
Since $g\Delta=o(1)$, the factor $z\deq\frac78(1-\Delta)^{g-1}$
exceeds $1/2$. We compute $z$ to $P$ binary places in polynomial time
by summing Eq.~\eqref{eq:tail}, since $M=2^q$ is polynomial in $P$.
An additional test of acceptance probability $1/(2z)$, rounded to $P$ bits,
reduces the zero block to $F/2$ up to error $\rate$. One amplification
step~\cite{berry} then gives joint error $\rate$ (\appref{a:tools}).

Amplification uses two calls to the circuit and one to its inverse.
Replacing the ideal batches by Lemma~\ref{lem:short} adds only $\rate$
error, since the reflections leave their workspace untouched.
The number of batches is constant. Including the arithmetic and phase
correction, we use $O(P)$ gates and auxiliary qubits in depth $O(\log P)$.
This proves Lemma~\ref{lem:accurate}.\hfill$\square$

\section*{Acknowledgments}\label{sec:ack}

We thank Robin Kothari, Daniel Miller, Raul Jayant Rao, and
Rolando Somma for stimulating discussions. A.A.M., L.B., and J.E. acknowledge
support from BMFTR through PhoQuant, QPIC, Hybrid++, QR.N, PASQUOPS,
and QSolid, from BMWK
through EniQmA, and from DFG through CRC~183. They also acknowledge support
from the EU Quantum Flagship through PasQuans2 and Millenion, Munich Quantum
Valley, Berlin Quantum, and the European Research Council through the
Advanced Grant DebuQC. A.A.M. also acknowledges a
2025 Google PhD Fellowship and Anthropic's AI for Science program.

% The bibliography is complete in this file. Skip REVTeX's automatic .bbl lookup.
\makeatletter
\let\auto@bib@innerbib\@empty
\makeatother

\appendix
\section{Technical proofs}\label{app:all}
\noindent
We prove Lemma~\ref{lem:short} in Sections~\ref{a:batch}--\ref{a:binary},
the phase correction in Sections~\ref{a:terms}--\ref{a:small}, the
quasilinear preprocessing bound in Sections~\ref{a:fast}--\ref{a:loss}
and the lower bounds in Sections~\ref{app:lower} and~\ref{app:tcount}.

\partproof{Circuit identities and cost conventions}{a:tools}
Throughout the construction $P$ is a sufficiently large power of two and
$\lambda\deq\log P$. We say that a circuit has the \emph{batch cost}
if it uses $O(P)$ gates and auxiliary qubits in depth $O(\lambda)$.

\para{Zero blocks}
If $\Pi$ projects onto acceptance, flagging rejection after $U$ and
undoing $U$ gives $J^\dagger U^\dagger\Pi UJ$. Its diagonal entries
are acceptance probabilities. Preparing a uniform control with Hadamards
and undoing them after the controlled operation averages the zero blocks.
Successive circuits with separate auxiliary registers multiply them.

\para{Removing a common factor}
Given a zero block within $\eta$ of $zV$ for $V$ unitary and $1/2\le z\le1$,
we add a test that accepts a uniform $b$-bit integer below
$2^b/(2z)$ rounded to the nearest integer. The resulting circuit $U$ has $Z=\block U=V/2+O(\eta+2^{-b})$
in operator norm. With $D=I-2JJ^\dagger$, one amplification
step~\cite{berry} gives $U_*=-UDU^\dagger DU$ and
\begin{equation}\label{eq:cubic}
\begin{aligned}
 \|U_*J-JV\|_{\op}^2
 &=\|2I-V^\dagger\block{U_*}-\block{U_*}^\dagger V\|_{\op}\\
 &\le2\|3Z-4ZZ^\dagger Z-V\|_{\op}\\
 &=O(\eta+2^{-b}).
\end{aligned}
\end{equation}
In the first line we use $\|X\|_{\op}^2=\|X^\dagger X\|_{\op}$. In the second
we expand the reflections to get $\block{U_*}=3Z-4ZZ^\dagger Z$.
In the last we replace one factor at a time by $V/2$, using $\|Z\|_{\op}\le1$.

For state preparation we use the input projector $\ket0\bra0$ and let
$\Pi$ project onto the subspace with clean auxiliary qubits. With $v=\Pi U\ket0$
the same expansion gives
\[
 -\Pi U(I-2\ket0\bra0)U^\dagger(I-2\Pi)U\ket0
 =3v-4v(v^\dagger v)=(3-4\|v\|^2)v .
\]
We implement the global minus sign using $(XZ)^2=-I$ for Pauli $X,Z$.

\para{Composing circuits}
Multiplying $UJ-JV$ by $U^\dagger$ on the left and $V^\dagger$ on the
right gives $JV^\dagger-U^\dagger J$, so inverses have the same joint
error. Errors add under composition, since
\[
 \|U_2U_1J-JV_2V_1\|_{\op}
 \le\|U_2(U_1J-JV_1)\|_{\op}+\|(U_2J-JV_2)V_1\|_{\op}
 \le\textstyle\sum_{i=1}^2\|U_iJ-JV_i\|_{\op}.
\]
Taking $X_1=UJ$ and $X_2=JF_{2^n}$ tensored with the identity on any reference system,
\[
 \|X_1\rho X_1^\dagger-X_2\rho X_2^\dagger\|_1
 \le \|(X_1-X_2)\rho X_1^\dagger\|_1+
      \|X_2\rho(X_1-X_2)^\dagger\|_1
 \le 2\|X_1-X_2\|_{\op}\|\rho\|_1 .
\]
Tracing out the workspace is contractive, proving the first line of Eq.~\eqref{eq:err}.

\para{Reversible arithmetic}
We save intermediate bits, copy the output and undo the computation.
Bounded fan-in and fan-out give constant overhead. We obtain Toffoli
by conjugating a controlled-controlled $Z$ by Hadamards on the target
and implement the phase by
$4abc=a+b+c-(a\oplus b)-(a\oplus c)-(b\oplus c)+(a\oplus b\oplus c)$.
A binary tree computes all prefixes of constant-size maps by combining
children on the way up and passing the preceding composition down.
This gives linear size and logarithmic depth for addition, comparison
and reflection about zero. To sum integers, reduce three bits of the
same weight to their parity and carry until only two rows remain and
add them. Each reduction saves one bit. Grouping equally long rows in
triples gives logarithmic depth. Any wire permutation takes two layers of
swaps since each cycle $i\mapsto i+1$ is the product of $i\mapsto-i$ and
$i\mapsto1-i$ modulo its length.

To invert Figure~\ref{fig:parallel}, set $h_g=s_g$, $c_g=0$.
For $i<g$ write $s_i=Mh_i+l_i$ and recover the carry $c_i$ from
\[
 c_i=\id\{(h_{i+1}-c_{i+1})\bmod M>l_i\},\qquad
 x_i=(h_i-c_i)\bmod M,\qquad d_i=(l_i-x_{i+1})\bmod M .
\]
Indeed, $x_{i+1}+d_i$ wraps precisely when $l_i<x_{i+1}$. Evaluate the
first map at both possible inputs and compute all suffix compositions.
We can thus erase the old registers in parallel. Equation~\eqref{eq:y}
adds the unsigned high words shifted by one digit and subtracts their
sign bits shifted by two, using two full-width additions.

\para{The controlled QFT}
Joint error controls the relative phase. A controlled CNOT is a Toffoli.
For $T$, compute the AND, apply $T$ and uncompute. For $H$, use
$H=VZV^\dagger$ with $V=T^2HTH$ and control only $Z$. In the parallel
circuit distribute the control to all gates with a CNOT tree and undo
the tree afterwards. In the successive circuit reuse the same control.
Inverses replace $T$ by $T^7$. For $n\le3$ the standard QFT is exact
in this gate set since all its phases are controlled powers of $T$.

\partproof{Why we check the Fourier labels twice}{a:batch}
We want to apply the phase $\e(x\cdot y/m)$ to two lists of $K$ words.
We first show how two ideal checks give this phase up to a common factor.
We allow any modulus $m\ge2$ for use in Section~\ref{a:fast}. For
$z\in\Z_m^K$ write
\[
 \ketf m z\deq m^{-K/2}\sum_{x\in\Z_m^K}\e(z\cdot x/m)\ket x,\qquad
 S_y\ket x\deq\ket{x-y\bmod m}.
\]
Thus $S_y\ketf m z=\e(z\cdot y/m)\ketf m z$. We extend modular permutations
by the identity on invalid values of the target word.

\para{The first check}
Let $A_u$ prepare $\ket{\psi_u}$ and let $\Pi_u$ project onto Fourier
label $u$ and zero in any specified auxiliary registers. In
Figure~\ref{fig:twice} we obtain
\begin{equation}\label{eq:first}
 \bra{\psi_u}\Pi_u S_y\ket{\psi_u}
 =\e(u\cdot y/m)\underbrace{\bra{\psi_u}\Pi_u\ket{\psi_u}}_{r_u}.
\end{equation}
Indeed, $\Pi_u S_y=\e(u\cdot y/m)\Pi_u$. The probability $r_u$ of passing
the check can depend on $u$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.7cm,wire/.style={line width=.55pt,draw=ink!80},
    box/.style={rectangle,draw=ink,fill=white,rounded corners=.9pt,inner sep=2pt,
     minimum width=10mm,minimum height=5.1mm},tall/.style={box,minimum height=12mm},
    pt/.style={circle,fill=ink,inner sep=1.5pt},font=\small]
 \foreach \y/\inpt/\outpt in {2/{\ket{y}}/{\ket{y}},1/{\ket{u}}/{\ket{u}},0/{\ket{0}}/{\bra{0}}}{
   \draw[wire] (0,\y) node[left] {$\inpt$} -- (11.4,\y) node[right] {$\outpt$};}
 \draw[wire] (1.5,1) node[pt]{} -- (1.5,0) node[box,fill=accent!6] {$A_u$};
 \node[above,font=\scriptsize] at (3.15,0) {$\ket{\psi_u}$};
 \draw[wire] (4.4,2) node[pt]{} -- (4.4,0) node[box,fill=accent!6] {$-y$};
 \draw[wire] (6.84,1) node[pt]{} -- (6.84,0) node[box,fill=teal!7] {check};
 \draw[wire] (9.74,1) node[pt]{} -- (9.74,0) node[box,fill=accent!6] {$A_u^\dagger$};
 \draw[wire] (5.43,-1) node[left] {$\ket0$} --(8.43,-1) node[right] {$\bra0$};
 \draw[wire] (6.84,-.25) -- (6.84,-1) node[box,fill=teal!7] {flag};
\end{tikzpicture}
\caption{\textbf{Checking a Fourier label.} The bras select the zero block
in Eq.~\eqref{eq:first}. For the second check we use this entire circuit
to prepare the state tested in Eq.~\eqref{eq:second}.}\label{fig:twice}
\end{figure}

\para{The second check}
With $y$ fixed, run the first circuit on a uniform superposition of labels
$u$. Call its output $\ket{\Psi_y}$ and write $0$ for the whole first
workspace. Use this preparation in Figure~\ref{fig:twice}, now subtracting
$x$ and checking for $\ketf m y\ket0$. The new zero block is
\begin{equation}\label{eq:second}
\begin{aligned}
 \bra{\Psi_y}(\ketf m y\bra{f_y^{(m)}}\otimes\ket0\bra0)S_x\ket{\Psi_y}
 &= \e(x\cdot y/m)\,|\braket{f_y^{(m)},0|\Psi_y}|^2\\
 &= \e(x\cdot y/m)\left|\frac1{m^K}\sum_u \e(-u\cdot y/m)\e(u\cdot y/m)r_u\right|^2\\
 &= \e(x\cdot y/m)\left(\frac1{m^K}\sum_u r_u\right)^2 .
\end{aligned}
\end{equation}
In the first line we apply Eq.~\eqref{eq:first} with label $y$. In the second
we expand the Fourier bra and substitute the first zero block.
The phases cancel, leaving a factor independent of $x$ and $y$.

If each check approximates its projector to operator error $\eta$, the
first changes the overlap by at most $\eta$ and its squared modulus by
at most $2\eta$. The second adds at most $\eta$. This holds on superpositions
since the circuit preserves $x,y$.

\para{How to check a list}
Take $K=\Theta(P/\lambda)$, padding by zero pairs as needed.
Section~\ref{a:graph} gives a linear map $E$ over $\Z_m$ with $2K$ outputs
such that distinct inputs differ on at least $\delta K$ outputs after
encoding. We compare $Ez$ with $Eu$ on Fourier input $\ketf m z$ and
proposed label $u$. Each single-word test accesses its label only by
a subtraction or its inverse (Sections~\ref{a:width} and~\ref{a:local}).
We combine the subtractions on the $2K$ probe values $v$ using
\[
 S_{E^{\mathsf T}v}\ketf m z
 =\e(z\cdot E^{\mathsf T}v/m)\ketf m z
 =\prod_i\e((Ez)_i v_i/m)\ketf m z .
\]
We undo the arithmetic after each subtraction. For fixed $z$, the phase
factors over the probes, so independent probes stay independent.
Accept when fewer than $\delta K/2$ comparisons disagree, flag rejection
and undo the tests. The estimate in Section~\ref{sec:accurate} bounds the
operator error by $\rate$ since the block is diagonal in the Fourier basis.
Computing $E,E^{\mathsf T}$ and counting disagreements have the batch cost.

\para{The scalar for a batch}
Write $\prep y$ for the squared overlap of one preparation with $\ketf m y$
and zero workspace, and put $\mu=m^{-1}\sum_{y<m}\prep y$. Independent
preparations give $r_u=\prod_i \prep{u_i}$. Thus for a power of two $m$, Eq.~\eqref{eq:second} gives
\begin{equation}\label{eq:batchscalar}
 \left(\frac1{m^K}\sum_u\prod_i \prep{u_i}\right)^2
 =\left(\frac1m\sum_{y<m}\prep y\right)^{2K}=\mu^{2K}.
\end{equation}

\partproof{From one word to a batch of short transforms}{a:width}
We reduce Lemma~\ref{lem:short} to two operations on a single word.

\begin{lemma}[One word]\label{l:seed}
For every sufficiently large power of two $s$, we can implement the phase
$\e(xv/2^s)$ with joint error $2^{-\Omega(s)}$ while preserving the two
$s$-bit input registers in the computational basis.
We can also read a label $u$ from $\ketf{2^s}u$ with probability $1-o(1)$,
leaving that Fourier state unchanged. Each circuit uses $O(s)$ gates. We can generate it in $2^{O(s)}$
bit operations and simulate it to $b$ binary places in
$2^{O(s)}\operatorname{poly}(b)$ bit operations.
\end{lemma}
We prove Lemma~\ref{l:seed} in Section~\ref{a:seed}.

\begin{proof}[Proof of Lemma~\ref{lem:short}]
It suffices to treat $s=2q$ and $N=2^s$. For shorter words we pad a
transform as in Section~\ref{sec:block} or shift one input of a product
phase by $s-a$ bits. Choose $C$ in Section~\ref{sec:parallel} large enough
that the phase error of Lemma~\ref{l:seed} is at most $P^{-200}$.

\para{The product phases}
Applying the phase to $y$ and a uniform $x<N$ prepares $\ketf N y$
with squared overlap $\prep y\ge1-P^{-100}$, including clean auxiliary qubits.
To check that $\ketf N z$ has label $y$, prepare a uniform $x$, subtract
$x$ from the Fourier state, apply the inverse phase at $(x,y)$ and undo
the Hadamards. The amplitude for all the test qubits to return to zero is
\[
 b_z(y)=\frac1N\sum_{x<N}\e(xz/N)\e(-xy/N)+O(P^{-200})
       =\id\{z=y\}+O(P^{-200}).
\]
The subtraction supplies the first phase and orthogonality gives the
last equality. Thus the acceptance probability $|b_z(y)|^2$ has error at most $P^{-100}$.
The two checks of Section~\ref{a:batch} now give the desired product
phase up to error $\rate$ and a factor $\mu^{2K}=1-o(1)$.
We remove this factor by Eq.~\eqref{eq:cubic}.

\para{Erasing the input of a transform}
The product phase takes $\ket x\ketp^{\otimes s}$ to $\ket x\ketf N x$.
We now have to erase $x$ while preserving $\ketf N x$. Let $V$ read
the Fourier label into an estimate register and let $p_x$ be the
probability of a correct estimate. We XOR the estimate into $x$ and
undo $V$. Projecting the old input onto zero keeps only correct estimates,
so the amplitude of also clearing the reader is
\[
 \bra{f_x^{(N)},0} V^\dagger \Pi_x V\ket{f_x^{(N)},0}=p_x ,
\]
where $\Pi_x$ projects onto estimate $x$. The reader preserves the Fourier state.

To remove the dependence on $x$, we first add a uniform shift $a$ modulo
$N$ (Figure~\ref{fig:erase}, see also Ref.~\cite{km}). After erasure
we undo $D_a\ket y=\e(ay/N)\ket y$ and the Hadamards on $a$. The zero
block sends $\ket x$ to
\begin{equation}\label{eq:reader}
 \frac1N\sum_{a<N}p_{x+a}D_a^\dagger\ketf N{x+a}
 =\left(\frac1N\sum_{u<N}p_u\right)\ketf N x
 =\bar p\,\ketf N x .
\end{equation}
Indeed, $D_a^\dagger$ removes the shift from the Fourier label and $x+a$
runs through all labels, giving their average success probability $\bar p$.
We swap the output onto the input wires.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.67cm,wire/.style={line width=.55pt,draw=ink!80},
    box/.style={rectangle,draw=ink,fill=white,rounded corners=.9pt,inner sep=2pt,
     minimum width=7.6mm,minimum height=5.1mm},tall/.style={box,minimum height=11.6mm},
    pt/.style={circle,fill=ink,inner sep=1.5pt},font=\small]
 \foreach \y/\inpt/\outpt in {3/{\ket{0^s}}/{\bra{0^s}},2/{\ket{x}}/{\bra{0^s}},1/{\ketp^{\otimes s}}/{\text{output}},0/{\ket{0}}/{\bra{0}}}{
   \draw[wire] (0,\y) node[left] {$\inpt$} -- (11.4,\y) node[right] {$\outpt$};}
 \node[box] at (.6,3) {$H^{\otimes s}$};
 \draw[wire] (2,3) node[pt]{} -- (2,2) node[box] {$+a$};
 \node[above,font=\scriptsize] at (2,3) {$a$};
 \node[above,font=\scriptsize] at (2.78,2.13) {$x+a$};
 \node[tall,fill=accent!6] at (3.5,1.5) {$\mathcal D$};
 \node[tall,fill=teal!6] at (5,.5) {$V$};
 \draw[wire] (6.4,0) node[pt] {} -- (6.4,2) node[box] {$\oplus$};
 \node[below,font=\scriptsize] at (6.4,-.01) {estimate};
 \node[tall,fill=teal!6] at (7.8,.5) {$V^\dagger$};
 \draw[wire] (9.3,3) node[pt]{} -- (9.3,1) node[box,fill=accent!6] {$D_a^\dagger$};
 \node[box] at (10.72,3) {$H^{\otimes s}$};
\end{tikzpicture}
\caption{\textbf{Erasing the input coherently.} $\mathcal D$ applies the
product phase, $V$ estimates the Fourier label and $\oplus$ erases
$x+a$ on a correct estimate. We undo $V$ before removing the shift $a$.}\label{fig:erase}
\end{figure}

\para{Normalizing the batch}
Although $\bar p=1-o(1)$, its $K$th power could be small. We therefore
amplify each word first, choosing a dyadic $b$ within $P^{-200}$ of
$1/(2\bar p)$. By Eq.~\eqref{eq:cubic} the zero block becomes $\gamma F_N$
with $\gamma=3b\bar p-4(b\bar p)^3$.
Since $1-\gamma=(1-2b\bar p)^2(1+b\bar p)=O(P^{-400})$, we have $\gamma^K=1-o(1)$,
so we can amplify the whole batch using $1/(2\gamma^K)$ rounded to $P$
places. This gives joint error $\rate$ for ideal product phases.
Replacing the constant number of phase batches by their implementations
on separate auxiliary registers adds only $\rate$ error.

\para{Cost}
Each single-word circuit uses $O(\lambda)$ gates. With $K=\Theta(P/\lambda)$
words in parallel, all operations have the batch cost.
We compute $\mu,\bar p$ by simulating the single-word circuits on all $N$
labels. Both $N$ and the state-vector length $2^{O(s)}$ are polynomial
in $P$. Thus $P$ places with $O(\lambda)$ guard bits suffice to compute
both batch factors to error $2^{-P}$ in polynomial time.
\end{proof}

\partproof{One family of sums for words and for phases}{a:graph}
The list check in Section~\ref{a:batch} needs $2K$ sums that reveal
a change in even one of $K$ words. We prove that a constant fraction
of the sums must change. Section~\ref{a:angles} uses the same sums on
angles, with a different notion of distance.

\para{The graph}
We describe the sums by a bipartite graph. Its $l$ left vertices
hold the inputs and each of its $l/t$ right vertices sums the inputs
of its neighbors, where $t\in\{2,4\}$.

The left and right degrees are $d$ and $td$, respectively, for a
sufficiently large constant $d\ge4^{13}$ depending on $t$.
Every set of $a\le\eta l$ left vertices has at least
$(1-\xi)da$ neighbors for constants $\xi=1/32$ and $\eta>0$. Thus at most
$2\xi da$ edges from the set go to a neighbor reached more than once.
Indeed, a neighbor reached $b\ge2$ times accounts for $b-1\ge b/2$
repeated edges.

Ref.~\cite[Theorem~5.2 and Eq.~(4.1)]{graph} gives these graphs for
$l=l_0\,8^i$, $i\ge0$, with neighbors computable in $\operatorname{polylog}l$
time. The base size $l_0$ may depend on $t$. Taking one, two or four
disjoint copies gives all $l_0\,2^j$ if we decrease $\eta$ by a factor of four.
For $t=4$ define $H_l$ by summing the inputs at the neighbors of each right
vertex. We use $t=2$ only for moving data in Section~\ref{a:route}.

\para{The encoder}
Take a base length $l_*$ among the allowed graph sizes and let $K=l_*4^J$. Starting with
$E_{l_*}x=(x,0)$, define recursively~\cite{spielman,wills}
\begin{equation}\label{eq:encode}
 v=E_{l/4}(H_l x),\qquad E_lx=\big(x,v,H_l(v,0),0\big).
\end{equation}
The first $H_l$ reduces the length by a factor of four. We encode these
sums recursively, pad the result $v$ from $l/2$ to $l$ entries and apply
$H_l$ again to spread any remaining differences. We pad the output to $2l$.

Write $\wt(x)$ for the number of nonzero words over $\Z_m$.
If $\wt(x)\le\eta l$, then $\wt(H_l x)\ge (1-2\xi)d \wt(x)\ge4^{12}\wt(x)$, since each right
vertex with just one nonzero input contributes a nonzero sum.
For later use we state the argument for any weight that adds under
concatenation. Suppose every nonzero input has weight at least $w_*$
and, for some $\delta>0$,
\[
 \wt(H_l x)\ge4^{12}\wt(x)\qquad\text{when }\wt(x)<\delta l .
\]
Let $D_l$ be the minimum weight of $E_l x$ over nonzero inputs.
For $l=l_*4^j$ with $j\ge1$ we have
\begin{equation}\label{eq:distance}
\begin{aligned}
 D_l &\ge\min\{\delta l,\,4^{12}D_{l/4}\}\\
     &\ge\min\{\delta l,\,4^{12}\delta l/4,\,4^{12j}w_*\}\\
     &=\min\{\delta l,\,4^{12j}w_*\}.
\end{aligned}
\end{equation}
For the first line, if $x$ or $v$ has weight at least $\delta l$, we
are done since both appear in the output. Otherwise $H_lx\ne0$, so
$\wt(v)\ge D_{l/4}$, and $H_l(v,0)$ has weight at least $4^{12}\wt(v)$.
In the second line we use induction, starting with $D_{l_*}\ge w_*$.
The middle term cannot be the smallest since $4^{12}/4>1$.

For words take $l_*=l_0$, $w_*=1$ and choose a fixed dyadic
$0<\delta\le\min(\eta,1/l_0)$. Thus any nonzero difference changes at
least $\delta K$ encoded words. We round $K$ up to the next allowed
length and pad with zero words.

\para{Cost of the word sums}
The encoder and its transpose use $O(K)$ additions in $O(\log K)$ layers.
For the transpose, pass each sum's coefficient to both inputs, adding
contributions at a common input. Passing reused values one level at a
time bounds the fan-out, with total size $O(\sum_{j\ge0}K/4^j)=O(K)$.
Delay reduction modulo $m$ until the end. Every sum has polynomially
many terms, so $O(\lambda)$ bits suffice. Keep each integer as two
strings, reducing triples to pairs as in Section~\ref{a:tools}. Each level
now takes constant depth. The final addition costs $O(\lambda)$ gates per word. For the moduli we
use, the reduction either keeps the low bits or uses the linear-size
division in Section~\ref{a:local}. This gives the batch cost.

\para{Rows of phases}
For a power of two $r$ take $l_*=l_0 r^3$.
In Section~\ref{a:angles} we need to process $r$ angles at a time.
We can arrange the vertices in rows of length $r$ so that every output
row sums cyclic shifts of input rows.

Indeed, at level $b$ the group $G_b$ of order $2^{3b-4}$ acts on the
graph by permutations that preserve the edges, and only the identity
fixes a vertex~\cite[Definition~4.1 and Theorem~5.2]{graph}.
We need an element of order $2^{b-2}$. Take the class of $1+4\mathrm i$
in this group of quaternions modulo $2^b$, up to odd scalar factors.
It belongs to $G_b$ since its norm is $17\equiv1\bmod8$.
Squaring $x+y\mathrm i$ with $x$ odd and $y$ even replaces $y$ by $2xy$.
Thus the imaginary part first vanishes modulo $2^b$ after $b-2$ squarings,
which proves the order claim.

The graph sizes grow by eight when $b$ increases by one.
Multiplying the base size by $r^3$ therefore raises $b$ by $\log r$,
so $2^{b-2}\ge r$ on every level, including the disjoint copies.
Use the orbits of the cyclic subgroup of order $r$ as rows, in the order
given by its generator. If one edge joins positions $i$ and $j$, the
translated edges join $i+a$ and $j+a$ for all $a$ modulo $r$.
These are precisely cyclic shifts. At each recursive call identify
input and output rows in this order, padding only by whole rows.
We list each orbit by applying the generator $r$ times.

\partproof{Preparing and reading a Fourier label}{a:seed}
\begin{proof}[Proof of Lemma~\ref{l:seed}]
By Section~\ref{a:batch}, it suffices to prepare and read an $s$-bit
Fourier label with probability $1-o(1)$ and to check a proposed label
with error $2^{-\Omega(s)}$. Only the check needs exponential accuracy.

For the first two tasks we use a binary code. Its encoder
$Gx=(x,C_0x)$ appends parity checks to the $k$ bits of $x$.
Section~\ref{a:binary} gives encoding and decoding circuits of size $O(k)$
with the following guarantee for sufficiently large $k$. If each bit
flips independently with probability at most $2^{-48}$, the error vector $e$
satisfies
\begin{equation}\label{eq:bin}
 \Pr_e[\operatorname{Dec}(Gx+e)=x\text{ for every }x\in\F_2^k]\ge1-k^{-5}.
\end{equation}
Here we add bits modulo two. Replacing the XORs of the encoder by
additions modulo $Q=2^m$ gives a map $\widetilde Gx=(x,Cx)$ with
$C\bmod 2=C_0$. This map and its transpose cost $O(km)$ gates each.

\para{Reading a list of short labels}
We first recover $t\in\Z_Q^k$ from $\ketf Q t$. Subtracting
$\widetilde G^{\mathsf T}r$ for a uniform list $r$ prepares
$\ketf Q a$ with $a=\widetilde Gt$ on the register $r$ and preserves
the original state (Section~\ref{a:batch}). Write $a[j]$ for the column
of bits in position $j$, starting at $j=0$ on the right.

Suppose we know the lower columns of $t$. They determine all incoming
carries and hence the lower bits of $a$. By Eq.~\eqref{eq:qft}, the
$(j+1)$st qubit from the left in $F_Q\ket{a_i}$ has state
\[
 \frac{\ket0+(-1)^{a_i[j]}\e((a_i\bmod 2^j)/2^{j+1})\ket1}{\sqrt2}.
\]
We undo the known phase to $w$ binary places and apply a Hadamard~\cite{kitaev}.
For fixed large $w$ the error probability is at most
$\sin^2(\pi 2^{-w})\le2^{-48}$. Conditional on a correct prefix the
errors are independent since the Fourier state is a product.

To decode the resulting column $a[j]+e$, run column $j$ of the encoder
with zero inputs and the known carries, initially zero. Its output $b_j$
is the contribution of the carries. Thus
\[
 \operatorname{Dec}(a[j]+e+b_j)
 =\operatorname{Dec}(Gt[j]+e)=t[j]
\]
on the event in Eq.~\eqref{eq:bin}. The first equality holds because
each sum bit is the XOR of its inputs and its carry. Running the column
with the recovered bits gives the next carries. We keep all intermediate
bits coherently. The $m$ steps cost $O(km)$ gates and fail with probability
at most $mk^{-5}$. We account for the fixed rotations below.

\para{Reading one long label}
Let $b$ be the smallest power of two at least $8\log s$, $R=2^b$,
$m=2b$, $Q=R^2$ and $k=s/m$. Write $u=\sum_{j=0}^{2k-1}u_jR^j$
and put $u_{-1}=0$. Subtracting $r+Rr'$ from $\ketf{2^s}u$ for
two uniform $s$-bit registers gives two new Fourier states with labels
$u$ and $Ru\bmod2^s$. Their $m$-qubit blocks, starting at the most
significant end, encode overlapping pairs of digits,
\[
\begin{array}{c|cccc}
 u &(u_1,u_0)&(u_3,u_2)&\cdots &(u_{2k-1},u_{2k-2})\\
 Ru&(u_0,0)&(u_2,u_1)&\cdots &(u_{2k-2},u_{2k-3}).
\end{array}
\]
The block for $(u_j,u_{j-1})$ has state
$\ket{\psi_j}=Q^{-1/2}\sum_{\ell<Q}\e(\theta_j\ell/Q)\ket\ell$,
where $\theta_j=Ru_j+u_{j-1}+\beta_j$ and
$\beta_j=\{u/R^{j-1}\}$ is the fractional part.
For an integer $z$ at circular distance $d>0$ from $\theta_j$ modulo $Q$,
\[
 |\braket{f_z^{(Q)}|\psi_j}|^2
 =\left|\frac1Q\sum_{\ell<Q}\e((\theta_j-z)\ell/Q)\right|^2
 \le\frac{1}{4d^2}.
\]
The geometric sum gives the inequality. Summing over $d>R/8$ gives
$O(1/R)$. These probabilities add since the reader preserves the
integer Fourier states. Starting at $j=0$, subtract the known $u_{j-1}$
from the estimate and round to the nearest multiple of $R$ modulo $Q$.
This gives $Ru_j$ whenever $d\le R/8$, since $d+\beta_j<R/2$.
Reading both lists costs $O(s)$ gates and fails with probability at most
$2mk^{-5}+O(k/R)=o(1)$.

\para{Preparing a long label}
Put $K=2k$ and $v_j=Ru_j+u_{j-1}$. To prepare $\ketf{2^s}u$ we use
the same pairs in reverse. Indeed, separating the output into $b$-bit
words from most to least significant gives
\[
 \ketf{2^s}u=\bigotimes_{j=0}^{K-1}\left(\frac1{\sqrt R}
     \sum_{\ell<R}\e(\theta_j\ell/Q)\ket\ell\right).
\]
Replacing $\theta_j$ by $v_j$ changes each factor by at most
$2\pi/R$ and leaves precisely the low $b$ qubits of $\ketf Q{v_j}$.
Thus preparing $\ketf Q v$ suffices since $2\pi K/R=o(1)$.
We may keep the other qubits as auxiliary registers.

\para{Encoding the phase}
We want the phase $\e(x\cdot v/Q)$ on a uniform list $x\in\Z_Q^K$.
We use the same code, now on $K$ words, and introduce one uniform word
in $r$ for each parity word of $\widetilde Gv=(v,Cv)$. The extra terms cancel in the exact phase,
\begin{equation}\label{eq:cancel}
 x\cdot v\equiv (x+C^{\mathsf T}r)\cdot v-r\cdot Cv
              \equiv (D,r)\cdot(v,-Cv)\pmod Q ,
 \qquad D\deq x+C^{\mathsf T}r .
\end{equation}
Thus we can compute $X=(D,r)$ and $V=(v,-Cv)$, apply $\e(X\cdot V/Q)$
and undo the additions. This prepares $\ketf Q v$ on $x$ and restores
$r$ to the uniform state. If we omit small rotations, the register $r$
will tell us which signs to correct.

\para{Omitting small rotations}
Keep only bit products $X_i[j]V_i[l]$ with $m-w\le j+l<m$ in
$X\cdot V/Q$. Higher terms are integers. The omitted rotations on
each bit $a=X_i[j]$ introduce a factor
\[
 \exp(-i\theta a)=\exp(-i\theta/2)
  \big(\cos(\theta/2)+i\sin(\theta/2)(-1)^a\big),\qquad
 0\le\theta\le 2\pi\sum_{l<m-w-j}2^{j+l-m}\le2\pi\,2^{-w}.
\]
Expanding the product gives a superposition of sign patterns on $X$.
Distinct patterns are orthogonal since $(x,r)\mapsto X$ permutes the
uniform strings. Their squared amplitudes therefore give independent
sign errors with probabilities $\sin^2(\theta/2)\le2^{-48}$.

\para{Removing the signs}
Fix a pattern and undo the additions. We correct from the highest column
to the lowest. Write $d,a$ for the sign bits on $D[j],r[j]$ and
$\kappa_j$ for the contribution to $D[j]$ from lower carries. Over $\F_2$,
\begin{equation}\label{eq:signs}
\begin{aligned}
 d\cdot D[j]+a\cdot r[j]
 &=d\cdot(x[j]+C_0^{\mathsf T}r[j]+\kappa_j)+a\cdot r[j]\\
 &=d\cdot(x[j]+\kappa_j)+\underbrace{(a+C_0d)}_{\sigma_j}\cdot r[j].
\end{aligned}
\end{equation}
In the first line we separate the incoming carries. In the second we
collect the terms involving $r[j]$. Once we have removed the higher
signs, this is the only dependence on $r[j]$, so Hadamards on that column
give $\sigma_j$. We now recover the missing sign vector from
\[
 \operatorname{Dec}(0,\sigma_j)=\operatorname{Dec}\big(Gd+(d,a)\big)=d .
\]
Indeed, $Gd=(d,C_0d)$, and Eq.~\eqref{eq:bin} holds for all messages
simultaneously, even one determined by the errors $(d,a)$.
We cancel $(-1)^{d\cdot(x[j]+\kappa_j)}$, undo the decoder and keep $\sigma_j$.

Compute the carries once from low to high. Before applying the Hadamards
at column $j$, undo the work for that column. The remaining records depend
only on lower bits and suffice to compute $\kappa_j$. This costs $O(K)$
gates per column and $O(s)$ in total. The squared weight of correctly
decoded patterns is at least $1-mK^{-5}$. All these orthogonal components
have the desired Fourier state on the data. Projecting onto this state
leaves them unchanged, so their cross term with the other components
vanishes. This proves preparation with probability $1-o(1)$.

\para{Checking the label}
Even a wrong label that changes just one qubit must be detected.
Section~\ref{a:angles} gives $L=\Theta(s)$ integers $c_i$ such that
for every $z\ne u$ the phases $c_i(z-u)/2^s$ have average distance
at least $\nu>0$ from zero modulo one. For uniform bits $a_i$, subtract
$\sum_i c_i a_i$ from $\ketf{2^s}z$ to prepare
\[
 \bigotimes_{i=1}^L\frac{\ket0+\e(c_i z/2^s)\ket1}{\sqrt2}.
\]
Write $\T=\mathbb R/\Z$ and $\dT t=\min_{n\in\Z}|t-n|$.
Undo $c_i u/2^s$ to within $\delta$
turns, apply Hadamards and count the ones. The mean fraction of ones is
at most $\pi^2\delta^2$ for $z=u$ and at least $4(\nu-\delta)^2$ otherwise,
by $|\sin(\pi t)|\ge2\dT t$ and convexity of the square.
Choose a fixed small $\delta$ and a threshold in the gap.
The bits are independent for fixed labels, so Hoeffding's inequality gives
error $2^{-\Omega(s)}$. Flag rejection and undo the test.
Section~\ref{a:angles} computes both the shift and the angles in linear size.

\para{Fixed phases}
So far we have treated rotations by multiples of $2^{-w}$ turns as
exact, for fixed $w$. Prepare $2^{-w/2}\sum_{\ell<2^w}\e(\ell/2^w)\ket\ell$ once.
Subtracting $2^{w-j}$ gives phase $\e(2^{-j})$ by the subtraction identity. We condition the subtraction on the required bits. To prepare the
register, start in $\ketp^{\otimes w}$ and apply $w$
single-qubit phases. For each desired entry $\zeta$, write $\zeta/2$
as a convex combination of $1,i,-1,-i$, whose convex hull contains the
disk of radius $1/2$. Round the cumulative probabilities to $s$ bits
and select the phase by comparison with a uniform integer. Applying
Eq.~\eqref{eq:cubic} implements the gate with joint error $O(2^{-s/2})$
in $O(s)$ gates. Reusing the register costs only $O(1)$ gates per rotation.
Only its preparation and inverse contribute error, by comparison with
the ideal register throughout.

\para{Finishing the proof}
We apply the two checks of
Section~\ref{a:batch} to one word with $m=2^s$, using exact uniform
labels and allowing arbitrary preparation workspace in the first check.
The common scalar in Eq.~\eqref{eq:second} is $1-o(1)$. Compute it to
$s$ places by simulating the preparation for each $u$ and projecting
onto $\ketf{2^s}u$, then use Eq.~\eqref{eq:cubic}. The number of gates is
$O(s)$. Simulation takes $2^{O(s)}$ bit operations, including the sum
over $u$, since $O(s)$ guard bits suffice even for exponential growth of
rounding errors. To preserve the inputs, run on computational-basis copies
and undo the copying. This costs $O(s)$ additional gates.
\end{proof}

\partproof{Making a wrong label visible on many qubits}{a:angles}
For the check in Section~\ref{a:seed}, a wrong label must change many
phases. Testing $s$ multiples separately could take $O(s^2)$ gates.
We show how to share the additions.

\begin{lemma}\label{l:spread}
We can choose $L=\Theta(s)$ integers $c_i$ such that for every
$0<h<2^s$,
\begin{equation}\label{eq:spread}
 L^{-1}\sum_{i=1}^{L}\dT{\frac{c_i h}{2^s}}\ge\nu
\end{equation}
for a constant $\nu>0$. Given $u$, we can approximate all the angles
$c_i u/2^s$ modulo one to any fixed precision with $O(s)$ Boolean gates.
Given bits $a_i$, we can compute $\sum_i c_i a_i\bmod 2^s$ exactly with
$O(s)$ gates. We can generate the circuits in $2^{O(s)}$ bit operations.
\end{lemma}

\begin{proof}
We construct two lists of $O(s)$ angles. It suffices that for every
nonzero $h$ the sum of distances from zero is $\Omega(s)$ on one list.

Take the smallest power of two $r\ge s^{3/10}$ and the smallest
$K=l_0r^3 4^J\ge s$ as in Section~\ref{a:graph}. Arrange the first $K$
successive doublings of $h/2^s$ modulo one into rows of length $r$.
Starting with $b_i=2^{ir}h/2^s\bmod1$, row $i$ of the array $X$ is
\[
 \underbrace{b_i,\ 2b_i,\ \ldots,\ 2^{r-1}b_i}_{\text{row }i}
 \ \xrightarrow{\ \times 2\ }\ b_{i+1}\qquad(\bmod 1),\qquad 0\le i<K/r .
\]
Our first list consists of the $2K$ entries of $E_KX$. This encoder
adds cyclic shifts of rows. A shift preserves the doubling rule if
doubling the last entry gives the first, as for $(1,2,4,8)/15$.
We first analyze such \emph{cyclic} rows. The second list handles the
case where the actual rows are far from cyclic.

\para{Cyclic rows}
For an array $Y$ of $l$ entries in cyclic rows write
$\wt(Y)=\sum_v\dT{Y_v}$. Adding shifted cyclic rows gives a cyclic row.
Let $S$ contain the positions of distance at least $1/16$ from zero.
For $\wt(Y)<\delta l$ and $\delta<\eta/16$ we have
\begin{equation}\label{eq:cyc}
\begin{aligned}
 \wt(H_lY)
 &\ge d\sum_{v\in S}\dT{Y_v}-\xi d|S|-d\sum_{v\notin S}\dT{Y_v}\\
 &\ge d(3/4-16\xi)\wt(Y)\ge4^{12}\wt(Y).
\end{aligned}
\end{equation}
In the first line we count the outputs with one neighbor in $S$.
Since $|S|\le16\wt(Y)\le\eta l$, at most $2\xi d|S|$ edges from $S$
are lost, each of weight at most $1/2$. By the triangle inequality,
the other inputs can decrease the sum by at most their total incident
weight. In the second line we use
$\sum_{v\notin S}\dT{Y_v}\le\wt(Y)/8$.
Indeed, a distance below $1/16$ grows eightfold in three doublings,
and moving three places along every cyclic row permutes the entries.

Any positive distance reaches at least $1/4$ under repeated doubling.
We can therefore apply Eq.~\eqref{eq:distance} with $w_*=1/4$ and obtain,
for nonzero cyclic rows,
\[
 \wt(E_K Y)\ge\min\{\delta K,4^{12J}/4\}=\delta K .
\]
Here $4^J=K/l_*=\Theta(s^{1/10})$, so the second term grows as $s^{6/5}$
while $K=\Theta(s)$.

\para{Small boundary values}
Suppose $\dT{b_i}\le s^{-c_*}$ for all $i$ and a sufficiently large fixed integer $c_*$.
Since $b_{K/r}=0$, every row satisfies
\[
 \dT{(2^r-1)b_i}=\dT{b_{i+1}-b_i}\le2s^{-c_*}.
\]
Rounding $b_i$ to the nearest multiple of $1/(2^r-1)$ changes it by
at most $2s^{-c_*}/(2^r-1)$. Doubling these rounded values gives cyclic
rows $Y$ with each entry within $2s^{-c_*}$ of the corresponding entry
of $X$. Since $X$ contains $1/2$, we have $Y\ne0$. Each output sums at most
polynomially many entries counting repetitions, by the logarithmic depth
and constant fan-in in Eq.~\eqref{eq:encode}. Choosing $c_*$ large enough
therefore gives $\wt(E_KX)\ge\delta K/2$.

\para{A large boundary value}
For the second list we only need the $k=K/r=O(s^{7/10})$ boundary
values $b_i$. Put them in a cube of side $B=\lceil k^{1/3}\rceil$,
padding with zeros. Apply the same integer matrix $A$ along each axis
modulo one. We choose $A$ with $B$ columns and $O(B\log s)$ rows so that
\[
 \max_i\dT{x_i}\ge s^{-c_*}
 \quad\Longrightarrow\quad
 \dT{(Ax)_j}\ge 1/32\ \text{for at least a fraction }1/32\text{ of the rows}.
\]
The first application spreads a large entry along one line, the second
along a plane and the third throughout the cube. Thus at least a
fraction $32^{-3}$ of the entries have distance at least $1/32$.
Repeat this list of $O(k\log^3s)=o(s)$ entries until its length is
between $s$ and $2s$. This proves Eq.~\eqref{eq:spread} since both lists
are integer combinations of $h/2^s$.

To find $A$, choose a row $a$ uniformly in $\{0,\ldots,T-1\}^B$, where
$T=\lceil s^{c_*+2}\rceil$. If $\dT{x_i}\ge s^{-c_*}/2$, the geometric sum gives
\[
 |\E_a\e(a\cdot x)|\le (2T\dT{x_i})^{-1}\le s^{-2},\qquad
 \E_a\dT{a\cdot x}\ge(1-s^{-2})/(2\pi)>1/8.
\]
The second bound uses $1-\cos(2\pi t)\le2\pi\dT t$. By Hoeffding's
inequality and a union bound, $O(B\log s)$ rows give average distance
at least $1/10$ simultaneously on all such points of the mesh $T^{-2}$
in $\T^B$. Rounding to the mesh changes each input by at most $T^{-2}$ and each
output by at most $B/T=o(1)$. Hence the mean distance exceeds $1/12$,
which implies the claimed fraction. Searching all matrices and testing
the grid takes $2^{O(B^2\log^2 s)}\le2^{O(s)}$ time.

\para{Computing the second list}
The three matrix applications cost
$O(B^4\operatorname{polylog}s)=O(s^{14/15}\operatorname{polylog}s)=o(s)$
gates. Indeed, each axis has $O(B^2\log^2 s)$ lines, with $O(B^2\log s)$
products per line. All coefficients are polynomially bounded, so
$O(\log s)$ bits suffice, including guard bits. For the exact shift,
count the selected repetitions by trees of linear total size, then apply
$A^{\mathsf T}$ along the three axes. The resulting integer coefficients
multiply powers of two, so we add them at the corresponding bit positions.

\para{Computing the first list}
We can store many angles in a single string since consecutive entries
double. For an interval of length $b$ starting at $t$, store the first
$b+g$ binary places of $t$, with $g$ a large multiple of $\log s$.
The initial rows use slices of the input $u$. Even the last angle in
an interval has $g$ guard bits left.

Consider the descent in Eq.~\eqref{eq:encode}. Each output row sums
$4d$ shifted rows. Cut at every incoming interval boundary and wrap,
so the entries within each new interval still double. At level $j$ this
gives at most $\min(r,(8d)^j)$ intervals per row. With $D=8d$, the total
number of bits we use on the way down is
\begin{equation}\label{eq:packing}
\begin{aligned}
 \sum_{j=0}^J\frac{K}{r4^j}\big(r+g\min(r,D^j)\big)
 &\le O(K)+O(Kg/\sqrt r)+O(Kg\,4^{-\frac12\log_D r})\\
 &=O(s).
\end{aligned}
\end{equation}
In the first line we bound the number of intervals by $\sqrt r$ up to
level $\frac12\log_D r$ and by $r$ thereafter. In the second we use
$g=O(\log s)$ and $r\ge s^{3/10}$.

Adding the incoming slices modulo one costs linear size per interval.
The maximum error per angle grows by at most a factor $4d$ plus
$O(2^{-g})$ from truncation. Thus $O(\log s)$ levels allow any fixed
inverse-polynomial precision by increasing $g$. On the way back up we
can afford $w+C_1(j+1)$ bits per angle at level $j$, since
$\sum_j K(j+1)/4^j=O(s)$. Taking $C_1$ sufficiently large makes the
total rounding error at most $2^{-w}$, as each level multiplies errors
by at most $4d$.

\para{Computing the exact shift}
We transpose the integer sums underlying the two passes, before any
rounding. Reversing the return pass needs $O(j+1)$ bits per coefficient
at level $j$. For the descent we use the same intervals as above. If
$z_i$ are the coefficients in one interval, its contribution is
\[
 \sum_{i=0}^{b-1}z_i(2^i t)\equiv
 \left(\sum_{i=0}^{b-1}2^i z_i\right)t\pmod1 .
\]
Thus we pass a single $(b+O(\log s))$-bit integer to each incoming
slice, shifted by its starting position in the parent interval. Add the
direct contributions from the return pass once per level. By reducing
triples of bits as in Section~\ref{a:tools}, each sum costs only the
total length of its inputs and output. Equation~\eqref{eq:packing} thus
gives linear cost. Finally, shift the row sums by $ir$ and add modulo $2^s$.
\end{proof}

\partproof{A linear-size binary decoder}{a:binary}
We prove Eq.~\eqref{eq:bin}. One error in a group of bits is easy
to locate if we know the parity and the XOR of the addresses of its ones.
Several errors can give a misleading address, so we use nine partitions
and take a majority vote. We first assume that the checks are correct
and then protect them as well.

\para{The decoding rule}
Take $t=\lceil\log\log k\rceil$. We work in groups of
$L=2^{O(t^2)}=k^{o(1)}$ positions, specified below. In each of nine
partitions, called colors, divide a group into buckets of $256$ positions.
For each bucket we store its parity and the XOR of the eight-bit addresses
of the ones. This takes $81L/256$ check bits and $O(L)$ XORs.

Comparing these checks with those of the received word by XOR gives the
parity and address XOR of the errors. One error at address $13$ gives
$(1,13)$, but so do errors at $1,4,8$ since $1\oplus4\oplus8=13$.

Each bucket of odd parity votes for the position given by its address XOR.
We flip every bit with at least five votes and update the checks.
We then merge $256$ buckets of the same color and repeat. Thus at scale
$u=1,\ldots,t$ each bucket has $2^{8u}$ positions.

\para{Why the vote works}
Write $E_0$ for the original error set, $E_u$ for the errors left
after scale $u$ and put $A_0=E_0$.
Put a position in $A_u$ if, in at least five colors, its bucket contains
another position of $A_{u-1}$. We claim $E_u\subseteq A_u$. Indeed, if
$E_{u-1}\subseteq A_{u-1}$, every position outside $A_u$ has at least five
buckets with no other error. Each votes for it precisely when it is wrong.

We choose the buckets so that a position in $A_t$ implies a binary tree
with $2^t$ distinct leaves in $A_0$. An edge from scale $u$ chooses one
color and the address of another position in its bucket. Consequently
\begin{equation}\label{eq:tree}
\begin{aligned}
 \Pr[E_t\ne\varnothing]
 &\le\Pr[A_t\ne\varnothing]\\
 &\le L\,2^{40\cdot2^t}(2^{-48})^{2^t}
 \le L k^{-8}.
\end{aligned}
\end{equation}
In the first line we use $E_t\subseteq A_t$. In the second we choose the
root, describe the tree in at most $\sum_{u=1}^t2^{t-u+1}(4+8u)\le40\cdot2^t$
bits and use independence at the leaves. We chose $t$ so that $2^t\ge\log k$.

\para{Choosing the buckets}
We need long paths through several colors to end at distinct leaves.
At the same time, a path using only two colors should reach few positions
so we can compare their votes cheaply. We obtain both properties by
keeping track of the last two colors.
Use a basis indexed by the $72$ ordered pairs of distinct colors.
The binary matrix $M_i$ sends the basis vector for $(a,b)$ to that for
$(b,i)$ if $i\notin\{a,b\}$ and to zero otherwise. Thus $M_i^2=M_iM_jM_i=0$,
but a product is nonzero whenever no color repeats one or two steps
apart. To see the latter, start with a pair avoiding the first two
colors encountered from the right.

Let $D=8t(t+1)$. We identify the $L=2^{72^2D}$ positions with the $72\times72$ matrices
$X$ of polynomials over $\F_2$ of degree at most $D$ with constant term $I$.
We discard powers above $D$ in each product.
These form a group since the positive-degree part is nilpotent. The
bucket containing $X$ in color $i$ at scale $u$ is the coset
\[
 XH_i(u)=\{X(I+f M_i): f(0)=0,\ \deg f\le8u\}.
\]
Since $M_i^2=0$, multiplication in $H_i(u)$ adds the polynomials.
This gives the required nested partitions. The address relative to a
fixed bucket representative is the list of coefficients of $f$. Passing
to a parent pads it with zeros and XORs a fixed offset.

\para{Distinct leaves}
At a position in $A_u$ at least five colors lead to another position
in $A_{u-1}$. Exclude the incoming color, the preceding color on the path
and the color of the edge to the node's sibling, when present. At least two colors
remain for the children. This is why we use nine partitions. A path between two leaves
now has no repeated color at distance one or two, including at the fork.
Its edge factors in either direction are $I+f M_i$ with $f\ne0$.
In their product, the coefficient at the sum of the degrees is precisely
the nonzero product of the $M_i$. That degree is positive and at most
$2\sum_{u=1}^t8u=D$. Thus this coefficient survives, the product is
not the identity and the leaves are distinct. This proves Eq.~\eqref{eq:tree}.

\para{Keeping the circuit linear}
Visiting every bit at all $t$ scales would cost $O(Lt)$ gates.
Instead we store a constant number of records per bucket, each holding
an address, count or XOR in $O(u)$ bits. We show that one pass at
scale $u$ costs $\operatorname{poly}(u)$ gates per bucket. Even with
$O(u+1)$ passes the total is
\[
 O\left(L\sum_{u\ge1}(u+1)\operatorname{poly}(u)2^{-8u}\right)=O(L).
\]

\para{Comparing two colors}
Fix $i\ne j$ and work separately in each coset of the subgroup
generated by $H_i(u)$ and $H_j(u)$. Every product of three of
$M_i,M_j$ vanishes. Hence relative to a fixed representative, every
position in the coset has the form
\[
 I+x M_i+y M_j+a M_iM_j+b M_jM_i ,
\]
where $x,y$ have degree at most $8u$ and $a,b$ at most $16u$.
These coordinates are unique, since the four matrices send a basis
vector indexed by two other colors to four distinct vectors. In
particular, the coset contains at most $2^{O(u)}$ positions.

To find the destination bucket of color $j$, right multiply by
$I+f M_j$. This replaces $y$ by $y+f$ and $a$ by $a+xf$. Taking $f=y$
gives a unique representative with second coordinate zero. A fixed
header for each bucket gives the offset to its chosen address origin.
Thus we can compute the position and either bucket address in
$\operatorname{poly}(u)$ gates per record.

Within each such coset sort the proposals by position to count votes,
or by destination bucket to combine records. Include a header for each
bucket. A sorting network on $n'$ records takes
$O(n'\log^2(2n'))$ comparisons~\cite{batcher}. Here $\log n'=O(u)$,
so sorting, scanning equal keys and reversing the permutation to
return results cost $\operatorname{poly}(u)$ gates per record. We
compare each color with the other eight in turn. This also lets us
send each flip once to every color to update its checks. To pass a child's address XOR to its
parent, pad it with zeros and XOR in the fixed offset if the child's parity
is odd. Moving records between a parent and its $256$ children has the
same cost up to a constant factor.

\para{Recovering the full string}
Store each flip at scale $u$ once, in the first color voting for it.
Let $\Delta_u$ be this list. On the event $A_t=\varnothing$, we recover
the original errors by undoing the flips in reverse order,
\[
 E_t=\varnothing,\qquad E_{t-1}=\Delta_t,\qquad
 E_{u-1}=E_u\mathbin{\triangle}\Delta_u\quad(u=t-1,\ldots,1),
\]
where $\triangle$ denotes symmetric difference. To keep the lists short,
we store each position in one color, at most one per bucket.

Suppose we have stored $E_u$ at scale $u+1$. Send each record to its
child at scale $u$ and add $\Delta_u$. We now have at most two records
per bucket. Cancel duplicate positions, even across colors. This gives
$E_{u-1}$, which we must again store with at most one record per bucket.

Compute the counts and address XORs of the remaining positions in all
colors. Each bucket of count one proposes its only position. Assign a
proposed position to the first color proposing it, remove it from all
counts and XORs and pass the updated summaries to the parents.
Repeat at scales $u+1,\ldots,t$.

This assigns all positions. Indeed, we start with $E_{u-1}\subseteq A_{u-1}$.
Each position left after scale $v$ shared every bucket with another
position at the start of that scale. By induction it belongs to $A_v$,
so none remain after scale $t$. Send each assignment back to scale $u$ in its chosen color.
A bucket making an assignment was emptied, so its ancestors cannot
assign a second position inside it. At scale one we expand the addresses
and XOR the errors with the received word. We visit each scale $v$ only
$O(v+1)$ times. Fixed tie and overflow rules define a circuit on all inputs.

\para{Protecting the checks}
For a message of length $l\ge2L$, transmit its bits and recursively encode
the checks for its groups of $L$, padding the last group with known zeros.
The next length is at most $(81/256)(l+L)<l/2$. Below $2L$ bits repeat
each bit $2\lceil\log k\rceil+1$ times and take a majority. A union bound over subsets gives error at most
$2^{2\lceil\log k\rceil+1}(2^{-48})^{\lceil\log k\rceil}\le k^{-8}$
per repeated bit. Decode the levels in reverse order. The length and
both circuit sizes are $O(k+L\log k)=O(k)$. Summing Eq.~\eqref{eq:tree}
over the groups and including the repeated bits gives failure at most
$4k\cdot k^{-8}\le k^{-5}$. Since the good event depends only on the
physical errors, this proves Eq.~\eqref{eq:bin} for all messages at once.
We can list the groups and wires in polynomial time in $k$.\hfill$\square$

\partproof{Implementing a sum in superposition}{a:terms}
The phase $R$ in Eq.~\eqref{eq:phase} depends on both the input and the
output of $A$. We show how to implement a sum of such terms using one
call to the underlying circuit, and how to assign each term its coefficient.

\para{Testing bits before and after the circuit}
Suppose term $t$ requires some input bits and some output bits of $U$
to be one. Let $P_t$ and $Q_t$ project onto these two conditions.
For a uniform choice among $N=2^h$ strings $t$, the zero block in
Figure~\ref{fig:term} is
\[
 \frac1N\sum_{t=0}^{N-1}Q_t U P_t .
\]
Indeed, we flag rejection and undo the work for each test on its own
side of $U$. Keeping the choice until the end ensures that both tests
refer to the same term.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.61cm,font=\small,
 w/.style={draw=ink!85,line width=.55pt},
 b/.style={qft blue,minimum height=5mm,minimum width=9mm},
 c/.style={qft green,minimum height=5mm,minimum width=21mm},
 pt/.style={circle,fill=ink,inner sep=1.5pt}]
\foreach \y/\inpt/\outpt in {2/{\ket0}/{\bra0},1/{\text{data}}/{\text{output}},0/{\ket0}/{\bra0},-1/{\ket0}/{\bra0}}{
 \draw[w] (0,\y) node[left] {$\inpt$} -- (11.4,\y) node[right] {$\outpt$};}
\node[b] at (.8,2) {$H^{\otimes h}$};
\node[b] at (10.6,2) {$H^{\otimes h}$};
\draw[w] (3.15,2) node[pt]{} -- (3.15,1) node[c] {test $P_t$} -- (3.15,0) node[b] {flag};
\draw[w] (8.25,2) node[pt]{} -- (8.25,1) node[c] {test $Q_t$} -- (8.25,-1) node[b] {flag};
\node[above] at (5.7,2) {$t$};
\node[b] at (5.7,1) {$U$};
\end{tikzpicture}
\caption{\textbf{A term with both input and output tests.} The $h$ choice
qubits specify $t$ among $N=2^h$ strings. Even when a test involves many
bits, we apply $U$ only once.}\label{fig:term}
\end{figure}

\para{Assigning the coefficients}
Reserve probability $7/8$ for the constant term. Give each other term
a unique description fixing $w$ fair bits, including the routing choices.
The descriptions are disjoint and unused bits are free.
For weight $2^{-B}$ we use one more test,
\begin{equation}\label{eq:budget}
 \frac78\,2^{-B}
 =\underbrace{\frac18}_{\text{nonconstant terms}}\,
  \underbrace{2^{-w}}_{\text{description}}\,
  \underbrace{7\,2^{-(B-w)}}_{\text{additional test}} .
\end{equation}
For $3\le B-w\le P$ we accept if the first $B-w$ bits of a fresh
uniform string represent an integer below seven. A prefix scan checks
the initial zeros and a selector reads the last three bits.
We can omit terms with $B-w>P$ since the remaining operators have norm
at most one and $\sum 2^{-B}\le 2^{-P}\sum 2^{-w}\le2^{-P}$ on this set.

If a term is an average, its random draws already carry their probabilities.
For each draw we require a unique valid route. We compute $w$ by counting
the bits fixed by the description, including the route.

\para{Lists and runs}
To specify $a>0$ marked positions among $l$, use a binary tree padded
to a power of two. Starting at the root, specify the active children
of each active internal node by two bits. Require at least one active
child and reject padding leaves. Each set has one description fixing
at most $2a\lceil\log l\rceil$ bits.

When the marks start consecutive runs, a prefix scan sends the most
recent marked record to each slot. A reverse scan finds the next mark
or the end of the list, hence the run length. For $l$ records of $b$
bits the scans cost $O(lb)$ gates in depth $O(\log(2l)+\log b)$.
Compute all subtree activity flags first and distribute them to the
$b$ wires by parallel CNOT trees. Each level then takes constant depth.

\partproof{Copying records and reading bits}{a:route}
A term may request the same input bit many times. We first show how
to make the required number of copies of each record. We then apply
this procedure to blocks of a table, verifying that each request gets
one copy. All copies are of computational-basis strings, made by CNOTs
and uncomputed after use.
\para{Halving the number of slots}
To move a sparse list of records from $n$ slots to $n/2$ slots, use the
graph of Section~\ref{a:graph} with $t=2$ and one sender per left vertex.
At most $\eta n$ senders are active. In one round, each sender with
a neighbor reached by no other active sender takes its first such
neighbor and retires. No remaining sender is adjacent to a chosen
neighbor. Those still active had only shared neighbors, so by
Section~\ref{a:graph} their number falls by a factor of at least
$1/(2\xi)$ per round. Thus $O(\log n)$ rounds suffice.

Running these rounds at every level in succession would cost too much
depth. We choose a port (a neighbor index) for each active sender in
superposition, propagate occupancy through the switches and flag collisions.
Once we know the active sets, we check all levels in parallel by
recomputing the first available neighbor in each round.
Induction over the levels shows that exactly one choice of active ports
passes. This matters because two valid choices would double the coefficient
in Eq.~\eqref{eq:budget}. Each active port fixes a constant number of
bits. Each round tests a constant number of edges per vertex, so
checking one halving step takes $O(n\log n)$ gates in $O(\log n)$ depth.
We distribute the port controls to all data wires at once before
moving the records.

\para{Making the copies}
Given $l$ records of $b\ge\lceil\log(2l)\rceil$ bits and multiplicities
$m_j$ summing to $a\le l$, we need $m_j$ copies of record $j$ with
ranks $0,\ldots,m_j-1$. We use $O(l)$ slots and the same size and depth
as a scan in Section~\ref{a:terms}. Pad $l$ to a power of two. At level $i$ use $Cl/2^i$ slots with
$C=l_0\,2^j$ a large fixed constant. A record with current multiplicity
$m$ sets aside one copy of rank $m-1$ if $m$ is odd. Send the records
with $m\ge2$ through one halving step with new multiplicity $\lfloor m/2\rfloor$.
Stop when all multiplicities are zero or one. On returning, split
each copy of rank $r$ into two copies of ranks $2r,2r+1$. Together
with the copies set aside these occupy two lists of capacity $Cl/2^i$
each. One halving step returns them to a single list. For instance, for
$m=5$ we set aside rank $4$ and request two copies at the next level.
Splitting them on return gives ranks $0,1,2,3$.

In either direction at most $a/2^i$ records are sent at level $i$.
Choosing $C\ge1/\eta$ suffices. The unique route fixes
$O(\sum_i a/2^i)=O(a)$ bits. We first determine the routes without moving
the data. On the way down, compute $[m_j\ge2^i]$ for all $i$ by suffix
ORs of the initial counts. Shift each count and its list of flags right
before routing them. Nonsenders then carry only zeros, so the guessed
ports alone control these switches. On the way up, occupancy alone
determines the senders.

Once we know the active switches, we distribute their controls to all
$b$ data wires in parallel, then move the records through all levels.
Each level takes constant depth since splitting appends one rank bit
and setting aside an odd copy clears one bit of its count.
The size including the parallel port checks is
$O(\sum_i(l/2^i)(b+\log(2l)))=O(lb)$, as claimed.

\para{Reading a table}
Reading several entries of a table, possibly with repetitions, is called
\emph{multiselection}~\cite{hr}. We need a version in which we also control
the preprocessing time and the number of bits fixed by active requests.
\begin{lemma}\label{l:route}
Put $u=\lceil\log(2N)\rceil$. Given an $N$-bit table and $a$ active requests
in $O(N/u^4)$ slots, we can test that all requested bits are one using
$O(N)$ gates in depth $O(u)$. Each request list fixes $O(au^3)$ extra
routing bits uniquely, even for repeated addresses.
For a fixed classical table we can also verify proposed answers.
\end{lemma}

\begin{proof}
Divide the table into blocks of $\Theta(u^4)$ bits, a power of two.
Give each requested block as many copies as there are requests for it.
To show how we verify this assignment we first explain how to check a sort.

\para{Checking a sort}
For $l$ slots of $O(u)$ bits use a sorting network of $O(u^2)$
layers~\cite{batcher}. Supply each layer's outputs in superposition,
specifying the active slots by the subset tree and giving only these
slots a key and payload. Blanks sort last. Verify every comparator
and unchanged wire against the adjacent layers simultaneously. The input and a
fixed rule for ties determine all intermediate lists. If
$a$ records are active, this fixes $O(au^3)$ bits and takes
$O(lu^3)$ gates of depth $O(u)$. For fixed input occupancy this length is independent of the keys,
since a comparator always sends a lone blank to the same side.
An empty list needs no guesses.

\para{Matching the requests}
Specify the set of requested blocks by the tree and give each a positive
multiplicity, checking that the sum is $a$. Make the ranked copies as above. For each copy specify an offset and the request
slot it serves. We check that the lists of triples
\[
  (\text{block number},\,\text{offset},\,\text{original request slot})
\]
agree after sorting the requests and the copies. Require that within
each block the copy ranks start at zero and increase by one in this
order. These adjacent tests fix the assignment uniquely, even if several
requests ask for the same bit. Finally a binary selector on each copy
tests the bit at the indicated offset. For fixed tables we can guess the answers on the original slots,
route them as payload and check them against the selected bits.

With $l=\Theta(N/u^4)$ slots, padded as needed, copying and selecting cost
$O(N)$ gates, and both sorts cost $O(lu^3)=O(N)$. This proves the lemma.
\end{proof}

If $a=O(N/u^4)$ requests are spread over $O(N/u)$ slots, we first
compress them by repeated halving. We pad to an allowed graph size
and stop at a sufficiently large multiple of $N/u^4$ slots to keep
the density below $\eta$. The geometric sum gives $O(N)$ gates, $O(u)$
depth and $O(au)$ checked bits. The inverse switches return the answers.
All wiring is specified by trees, comparator indices and the graphs
of Section~\ref{a:graph}, so listing the circuits costs $\soft(N)$ bit operations.

\partproof{Restoring the missing phases}{a:small}
We now show how the bit tests in Figure~\ref{fig:term} supply the
phase $\e(R)$ of Eq.~\eqref{eq:phase}. The same argument gives the
diagonal correction needed in Section~\ref{a:fast}. For a related use
of a Taylor series to prepare a phase-gradient state, see Ref.~\cite[Sec.~5]{ztk}.

\begin{lemma}\label{l:small}
On inputs with $d_i<W$ and outputs with $|k_i|<W$, we can implement
the corrected matrix in Eq.~\eqref{eq:phase} as a zero block with
factor $7/8$ and operator error $\rate$, at the batch cost.
The same holds for the phase $\e(\rho\sum_i x_i y_i)$ on $O(P/q)$ pairs
of $2q$-bit words when $|\rho|\le 2^{-9q}$, given $\rho$ to $4P$ places.
\end{lemma}
\begin{proof}
Write $U$ for $A$ restricted to the indicated inputs and outputs, or
for $I$ in the diagonal case. The angle $\theta_{rc}$ to add to entry
$(r,c)$ is $2\pi R$ in Eq.~\eqref{eq:phase} and $2\pi\rho\sum_i x_i y_i$
in the diagonal case.

\para{From phases to bit tests}
Write the angle as a sum of products of bits. For each product $d$,
let $P_d,Q_d$ test its input and output bits, respectively. Then
\begin{equation}\label{eq:map}
 \bra r\exp(i\mathcal L)(U)\ket c=e^{i\theta_{rc}}\bra r U\ket c,
 \qquad \mathcal L(U)=\sum_d \sigma_d 2^{-e_d}\alpha_d Q_d U P_d .
\end{equation}
Indeed, $\mathcal L$ multiplies each entry by its angle, so the exponential
acts entrywise. We use signs $\sigma_d=\pm1$, exponents $e_d\ge100\lambda$
and a constant number of distinct scalars $\alpha_d\in[0,1)$.

For example, write $w_i[a]$ for bit $a$ of $w_i$, with bit zero the
least significant. The product $-w_i d_i/M^2$ in Eq.~\eqref{eq:phase} gives
\[
 -2\pi\,w_i d_i/M^2
 =-\sum_{a<q,\ b<\log W}2^{-(2q-a-b-3)}(\pi/4)\,w_i[a]d_i[b].
\]
Here $P_d$ tests $d_i[b]$ before forming $s$ and $Q_d$ tests
$w_i[a]$ before forming $y$ in Eq.~\eqref{eq:y}.
For $|k_i|<W$ write $k_i$ as its low $\log W$ bits minus $W$ times its
sign bit. Since $d_i<W$ and $\beta_i<1$, every bit product in $R$ has
weight at most $W/M\le2^{-128\lambda}$ before multiplying by $2\pi$. For the diagonal correction take
$\alpha=2\pi|\rho|\,2^{4q+128\lambda}<1$ and exponent
$4q+128\lambda-a-b$ for bits $a,b$ of the two words. These are input tests.

There are $O(P^2)$ terms. Each map $U\mapsto Q_d U P_d$ has norm at most
one, so the sum of weighted norms is at most $2^{-90\lambda}$ for large
$P$. Compute each scalar to $3P$ binary places~\cite{bz}.
The change in the map is $\rate$, hence so is the change in its exponential
by expanding in powers and replacing one factor at a time.

\para{Choosing the monomials}
Let $\ell,G$ be the smallest powers of two at least $\lambda^4,\lambda^6$,
respectively. Partition word locations into intervals of $G$ bits.
Group terms with $e_d<\ell$ by the interval containing their output word,
or their word pair in the diagonal case. Each such group reads only that
interval and its successor, including the corresponding offsets. Indeed,
a bit farther away in the fraction $\beta_i$ already contributes at least
$\ell$ places to the exponent. All terms with $e_d\ge\ell$ form one
further group. Since these maps commute,
\[
 \exp(i\mathcal L)=\prod_g\left(I+\sum_{j\ge1}
                     \frac{i^j\mathcal L_g^j}{j!}\right),
\]
where $\mathcal L_g$ is the sum in group $g$. Choose the nonempty
groups by the tree of Section~\ref{a:terms} and a positive degree $j_g$
for each. Each of the $k=\sum_g j_g$ factors chooses one term $d$ and
one binary digit $v\ge1$ of its scalar. Require that digit to be one.
All input tests precede $U$ and all output tests follow it, so even
a high power of $\mathcal L$ uses $U$ only once.

\para{Obtaining the factorial}
At degree $j$ in a group we need the factor $1/j!$.
Let $X_1,\ldots,X_j$ be independent uniform integers below
$P^3=2^{3\lambda}$. For $j\le P$,
\begin{equation}\label{eq:factorial}
 \frac1{j!}
 =\Pr[X_1<\cdots<X_j]\prod_{a=0}^{j-1}(1-a/P^3)^{-1}
 =\Pr[X_1<\cdots<X_j]\prod_{a=0}^{j-1}
       \sum_{b\ge0}2^{-2\lambda b}(a/P)^b .
\end{equation}
The first equality counts the $\binom{P^3}{j}$ strictly increasing lists.
The second expands each reciprocal. For index $b$ we obtain $(a/P)^b$
by testing that $b$ independent uniform $\lambda$-bit integers are below
$a$. Only $b$ enters the description, since the draws supply their own
probabilities.

\para{One cutoff for all the lists}
First discard total degree $k>P$. This costs $\rate$ since the sum of
norms at degree $k$ is at most $(2^{-90\lambda})^k/k!$.
In a remaining term each factor specifies a bit product $d$, a digit
$v\ge1$ and an index $b\ge0$ in Eq.~\eqref{eq:factorial}. Counting repetitions,
put $T=\sum(e_d+v)$, $J=\sum b$ and $B=T+2\lambda J$.
Let $E$ be the sum of terms with $B>P$. We can omit them since
\begin{equation}\label{eq:tailterms}
\begin{aligned}
 \|E\|_{\op}
 &\le \sum_{B>P}2^{-B}\le 2^{-P/2}\sum_{B>P}2^{-B/2}\\
 &\le 2^{-P/2}\sum_{k\ge1}
       \left(\sum_{d,v,b}2^{-(e_d+v+2\lambda b)/2}\right)^k
 =\rate .
\end{aligned}
\end{equation}
In the first line we sum over omitted terms. Each has norm at most
$2^{-B}$ since all tests are contractions. In the second we list the
factors in a fixed order of the groups. Each $d$ determines its group,
so summing over all ordered lists gives an upper bound. The sums over
$v,b$ are geometric and $\sum_d2^{-e_d/2}=O(P^2\,2^{-50\lambda})$.

\para{Counting the specified bits}
The cutoff gives $k\le P/(100\lambda)$ and $J\le P/(2\lambda)$.
We check all list capacities before use and substitute empty lists
on rejection. Let $w_0$ bits specify the factors and $w_1$ their routes.
For every nonconstant term, Eq.~\eqref{eq:budget} applies since
\begin{equation}\label{eq:room}
\begin{aligned}
 B-w_0-w_1
 &\ge T+2\lambda J-20k\lambda-w_1\\
 &\ge T+2\lambda J-20k\lambda-o(k\lambda)-O(J)-o(T)\\
 &\ge B/2\ge3 .
\end{aligned}
\end{equation}
For the first line, the group tree uses at most $2k(\lambda+1)$ bits.
We specify each active degree and, per factor, its type, two word
addresses, two bit positions, $v$ and $b$. Each field uses at most
$\lambda+2$ bits. We reject inconsistent fields. For the second line we count the routing bits below.
The last line uses $T\ge100k\lambda$.

\para{Nearby bits}
A local group needs a record of $O(G)$ data bits. Set $H$ to the largest
power of two at most $G/\lambda$. For degree $j_g$ request
$\lceil j_g/H\rceil$ copies of this record. By Section~\ref{a:route}
the copies have distinct ranks, cost $O(P)$ gates and fix $O(k)$ bits,
since the total is $O(P/G+k/H)=O(P/G)$. Each interval is in a bounded
number of original records. Reserve $H$ slots per copy. Rank and slot
give the position $a$ by a shift and addition. Lemma~\ref{l:route}
accesses the selected bits locally since $H=O(G/\log^4 G)$. This fixes
$O(k\log^3G)=o(k\lambda)$ bits. The route depends only on the chosen term. We uncompute all copies
of the input bits before $U$ and use the same route for the output bits.

\para{Ordering the draws}
Check adjacent integers within each copy for Eq.~\eqref{eq:factorial}.
For groups using several copies, verify a sort of the headers by group
and rank, carrying the first and last active integers as payload.
Compare endpoints of consecutive copies of the same group. The test
in Section~\ref{a:route} fixes one transcript for each draw, of length
independent of the integers. A group with $j_g>H$ contributes $\lceil j_g/H\rceil\le2j_g/H$
headers, so there are at most $2k/H$ among $O(P/G)$ slots. The cost is $O((P/G)\lambda^3)$ gates and
$O((k/H)\lambda^3)=o(k\lambda)$ checked bits. The group with large
exponents has consecutive slots, so adjacent comparisons suffice.
Making $b$ copies of each $a$ for the geometric tests fixes $O(J)$
bits by Section~\ref{a:route} and costs $O(P)$ gates.

\para{Distant bits and scalar digits}
At most $T/\ell\le P/\ell$ factors have $e_d\ge\ell$ or $v>\ell$. For these
requests use Lemma~\ref{l:route} on the full strings, first compressing
the active requests as in Section~\ref{a:route}. This fixes
$O((T/\ell)\lambda^3)=o(T)$ bits. For the other scalar queries, give
each consecutive set of $\Theta(\ell/\log^4\ell)$ slots the first
$\ell$ digits of each scalar. The local reads fix $O(k\log^3\ell)=o(k\lambda)$
bits and cost $O((P/\lambda)\log^4\ell+\ell)=O(P)$ gates.

This proves Eq.~\eqref{eq:room}. Since $q,G,H$ are powers of two,
addresses and exponents require only comparisons, shifts and additions.
Sum signs and powers of $i$ modulo four, count the specified bits, apply
Eq.~\eqref{eq:budget} and undo the work. We use a constant number of scans,
sums and routing steps, each at the batch cost.
\end{proof}

\para{Generating the circuit}
We have accounted separately for the small simulations and the
high-precision arithmetic. To list the remaining gates, enumerate the
trees, comparators and graph neighbors. Each gate and its incident wires
take $\operatorname{polylog}P$ bit operations to specify.
We can assign layers by scanning the circuit once per layer, sorting
the incidences by wire in each scan. With $O(P)$ gates and $O(\log P)$
layers this takes $\soft(P)$ bit operations.

\partproof{Quasilinear classical preprocessing}{a:fast}
The proof so far gives the optimal gate count and depth with polynomial
preprocessing. Two classical calculations are expensive. We simulate
circuits on $2q$-bit words in Section~\ref{a:width} and sum over $2^q$
frequencies in Eq.~\eqref{eq:tail}. We now show how to avoid both costs
while keeping the same quantum bounds.

\begin{proof}[Proof of the quasilinear bound in Theorem~\ref{thm:main}]
Let $p$ be the largest power of two at most $c\lambda$ and put $B=2^p$.
We simulate Lemma~\ref{l:seed} only at widths $p$ and $4p$. Choosing the
constant $c>0$ small enough makes this $2^{O(p)}$ cost at most $P^{1/4}$.

\para{The product phases}
We need the denominator $2^{2q}$ for Lemma~\ref{lem:short}, but the
smaller circuits give us denominators $D(B-j)$ for fixed integers
$D\ge1$ and $j\ge0$ (Section~\ref{a:local}). To see how these suffice,
write $2^{2q}=B^h$ with $h=2q/p$ a bounded integer.
Take $t=5h$ and choose rational numbers $v_1,\ldots,v_t$ satisfying
$\sum_j v_j j^{\ell-1}=\id\{\ell=h\}$ for $1\le\ell\le t$.
The Vandermonde matrix is invertible, so such numbers exist. The error is
\begin{equation}\label{eq:interp}
\begin{aligned}
 \rho\deq 2^{-2q}-\sum_{j=1}^t\frac{v_j}{B-j}
 &= B^{-h}-\sum_{\ell=1}^t B^{-\ell}
                   \sum_{j=1}^t v_j j^{\ell-1}+O_t(B^{-t-1})\\
 &=O_t(B^{-t-1}).
\end{aligned}
\end{equation}
In the first line we expand each reciprocal in powers of $1/B$.
In the second, only the term $B^{-h}$ survives in the sum.

Take $D$ to be a common denominator of the $v_j$. For term $j$ multiply
one input by $Dv_j$, reduce both modulo $D(B-j)$, apply the product
phase and undo the arithmetic. This takes $O(q)$ gates per pair.
Since $B^{-t}=2^{-10q}$, we have $|\rho|\le2^{-9q}$ for large $P$.
Lemma~\ref{l:small} gives the remaining phase $\e(\rho\sum_i x_i y_i)$
times $7/8$, which we remove by Eq.~\eqref{eq:cubic}.

\para{The short transforms}
To transform $p$-bit words we use Figure~\ref{fig:erase} with $s=p$
and the product phases just obtained. We need the mean success
probability $\bar p$ in Eq.~\eqref{eq:reader}. We keep it as a polynomial
in $\zeta=\e(1/B)$ by simulating the reader on all $B$ labels.
Indeed, each Fourier amplitude is a power of $\zeta$ divided by $\sqrt B$,
and all gate entries lie in $\Z[\zeta,1/2]$. In each probability the
normalization is $1/B$. Conjugate by reversing exponents and reduce them
modulo $B$. Each of the $2^{O(p)}$ paths uses $O(p)$ gates, so the
coefficients have $O(\lambda)$-bit numerators and a common denominator
of the same length.

We need only $O(\lambda)$ places of $\bar p$ to choose the cutoff $b$
in Section~\ref{a:width}. The resulting $\gamma$ is a polynomial of the
same form. Section~\ref{a:scalar} removes $\gamma^K$ without evaluating
every term to $P$ places. For larger widths, split each word into at
most $h$ subwords of $p$ bits and use Eq.~\eqref{eq:split} recursively.
Each subword couples to the whole remaining suffix. Padding shorter
transforms as in Section~\ref{sec:block} gives all widths up to $2q$
with a constant number of batches.

\para{The offsets}
Section~\ref{a:loss} gives the scalar $\tfrac78(1-\Delta)^{-(g-1)}$
in a zero block to error $\rate$. Multiplying Eq.~\eqref{eq:erase}
by this block leaves $(7/8)^2F$. The factor is known and exceeds $1/2$,
so we finish by Eq.~\eqref{eq:cubic}.

\para{Cost}
As we show next, each batch has error $\rate$ and takes $\soft(P)$ bit
operations to generate. The number of batches is constant, so summing
over the calls in Section~\ref{sec:block} gives the claimed bound.
\end{proof}

\partproof{Product phases for nearby moduli}{a:local}
For $m=D(B-j)$ we use the two checks of Section~\ref{a:batch}.
We must handle two changes. The modulus $m$ need not be a power of
two, and the shorter phase circuit gives less accuracy.

\para{Uniform labels}
To prepare a uniform label modulo $m$, start with a uniform integer
below $R_0=P^{300}$. Flag the last $R_0\bmod m$ values on a separate
qubit. The unflagged part has squared norm
$\beta=1-(R_0\bmod m)/R_0=1-O(P^{-299})$. Conditioned on a zero flag,
the quotient and remainder are independent and uniform. We use the
remainder as the label and retain the quotient.

\para{One Fourier coefficient}
Write $A(x,v)$ for the diagonal zero-block entry of the $4p$-bit
phase circuit of Lemma~\ref{l:seed}. For $T_0=\lfloor B^4/m\rfloor$,
$x,y<m$ and some constant $\alpha>0$,
\[
 |A(x,T_0y)-\e(xy/m)|
 \le |A(x,T_0y)-\e(xT_0y/B^4)|+2\pi m^2/B^4
 =O(P^{-\alpha}).
\]
Here we rounded $B^4/m$ down and used $p=\Theta(\log P)$.
By Fourier orthogonality the coefficient of label $z$ is
\begin{equation}\label{eq:bzy}
 a_z(y)\deq\frac1m\sum_{x<m}\e(-xz/m)A(x,T_0y)
 =\id\{z=y\}+O(P^{-\alpha}).
\end{equation}

\para{Comparing labels}
On input $\ketf m z$, subtract the uniform label $x$, apply the inverse
phase circuit at $(x,T_0y)$, copy the rejection flag and undo the
uniform preparation. The amplitude for all test qubits to be zero is
\[
 \frac{\lfloor R_0/m\rfloor}{R_0}\sum_{x<m}\e(xz/m)\overline{A(x,T_0y)}
 =\beta\,\overline{a_z(y)} .
\]
The copied flag excludes the incomplete cycle, and each complete cycle
contributes the same sum by Eq.~\eqref{eq:bzy}.
Thus the test errs with probability $O(P^{-\alpha})$, decreasing $\alpha$
if needed. A majority of a constant odd number of fresh tests gives an
acceptance probability $Q_z(y)$ within $P^{-400}$ of $\id\{z=y\}$.
We flag rejection and undo these tests.

\para{Preparing a label}
Apply the forward phase to a uniform label $x$ and check for $y$ as above.
Omitting the common quotient state, the component with all flags and
other auxiliary registers zero is
\begin{equation}\label{eq:prepare}
 v_y=\sqrt\beta\sum_{z<m}a_z(y)Q_z(y)\ketf m z,\qquad
 r_y\deq\|v_y\|^2=\beta\sum_{z<m}|a_z(y)|^2 Q_z(y)^2
 =1-O(P^{-\alpha}).
\end{equation}
The first equality uses Eq.~\eqref{eq:bzy} and the zero block of the
test. The norm follows by orthogonality. The component perpendicular
to $\ketf m y$ has norm at most $P^{-400}$, since $\sum_z|a_z(y)|^2\le1$.

To raise the squared norm $r$ without changing the direction, scale the
vector by $1/2$ and apply the state preparation step of Section~\ref{a:tools}.
The deficit squares at every step,
\[
 1-r_{\rm new}=1-r(3-r)^2/4=(1-r)^2(4-r)/4\le(1-r)^2 .
\]
After a constant number of steps the probability $\prep y$ of label $y$
and clean auxiliary registers, apart from the quotient, is at least $1-P^{-100}$.

\para{Two checks}
Let $\mu=m^{-1}\sum_{y<m}\prep y$. The first check allows its quotient
registers to be arbitrary. The second requires all the first circuit's
auxiliary qubits to return to zero and the new uniform labels to be valid.
Thus Eq.~\eqref{eq:second} gives the common factor
\begin{equation}\label{eq:general}
 \beta^K\left(\frac1{m^K}\sum_u\prod_i \prep{u_i}\right)^2
 =(\beta\mu^2)^K .
\end{equation}

\para{Arithmetic}
All these operations cost $O(\lambda)$ gates per word. Indeed,
for $B-j>j^4$ the geometric expansion gives
\[
 T_0=\left\lfloor\frac{B^4}{D(B-j)}\right\rfloor
 =\left\lfloor\frac{B^3+jB^2+j^2B+j^3}{D}\right\rfloor.
\]
Thus $DT_0$ is a sum of four shifted constants minus a known remainder
below $D$. To multiply by $T_0$, use shifts and fixed-integer arithmetic.
To divide by $m$, divide first by $D$, then by $B-j$ in base $B$. Each step divides $Br+b$ with $r<B-j$, $b<B$.
The quotient is $r+\lfloor(jr+b)/(B-j)\rfloor$, whose second term is
bounded. Recombine both remainders. There are only $O(\lambda/p)=O(1)$ digits.

\para{Computing the scalar}
For $\zeta=\e(1/(8m))$, Eqs.~\eqref{eq:bzy}--\eqref{eq:prepare}
give $\mu$ as a rational polynomial in $\zeta$. Indeed, the phase
circuit entries lie in $\Z[\e(1/8),1/2]$. Conjugate by reversing
exponents and reduce them modulo $8m$. The majority probability is a polynomial
in $\beta^2|a_z(y)|^2$. At each amplification the squared norm and
squared target amplitude acquire the same factor $(3-r)^2/4$.
This computes $\prep y$ without square roots. The coefficients have a common
denominator and numerators of $O(\lambda)$ bits since the number of
products in succession is constant. Direct polynomial arithmetic over all
$x,y,z$ takes $O(2^{5p}\operatorname{poly}(\lambda))$ time. Choose $c$
so that $8m\le P^{1/100}$. Then Section~\ref{a:scalar} removes
$(\beta\mu^2)^K$ in Eq.~\eqref{eq:general} at the batch cost.

\partproof{Removing the common amplitude of a batch}{a:scalar}
We have reduced two calculations to the same problem. The product phases
give the scalar $(\beta\mu^2)^K$ in Eq.~\eqref{eq:general}, and the
short transforms give $\gamma^K$ in Section~\ref{a:fast}. Both have
the following form.

\begin{lemma}\label{l:power}
Let $a=A(\zeta)$ satisfy $|1-a|\le P^{-90}$, where $\zeta=\e(h/N)$
for given integers $0\le h<N=P^{O(1)}$. Suppose $A$ has degree
$d\le P^{1/100}$ and rational coefficients with $O(\lambda)$-bit
numerators and a common $O(\lambda)$-bit denominator. For $1\le K=O(P)$
we can implement a scalar zero block $(7/8)^2 a^{-K}$ to error $\rate$
at the batch cost, with $\soft(P)$ classical bit operations.
\end{lemma}

For $\beta\mu^2$ we reduce powers modulo $8m$ with $m$ the word modulus
of Section~\ref{a:local}. For $\gamma$ we reduce them modulo $2^p$.
In both cases we remove the remaining factor $(7/8)^2$ by Eq.~\eqref{eq:cubic}.

\begin{proof}
We evaluate the polynomial at a nearby dyadic point and correct the
difference in superposition. This avoids computing each of its $d+1$
terms separately to $P$ places.

\para{The expansion}
Set $\ell=\lambda^4$. Choose a dyadic $\zeta_0$ with $O(\ell)$ bits within
$2^{-10\ell}$ of $\zeta$ and compute $A(\zeta_0+x)=\sum_{j=0}^d b_jx^j$
exactly. Put $t=2^{2\ell}(\zeta-\zeta_0)$ and $U_j=-2^{-\ell j}b_j/b_0$.
With this choice each power of $t$ carries a factor $2^{-\ell}$,
\[
 \delta\deq1-a/b_0=-\sum_{j=1}^d(b_j/b_0)(\zeta-\zeta_0)^j
             =\sum_{j=1}^d2^{-\ell j}U_j t^j .
\]
We can now expand the desired scalar as
\begin{equation}\label{eq:series}
\begin{aligned}
 a^{-K}
 &= b_0^{-K}(1-\delta)^{-K}\\
 &= b_0^{-K}
 \left(1+\sum_{h\ge1}\ \sum_{1\le i_1\le\cdots\le i_h\le K}\delta^h\right).
\end{aligned}
\end{equation}
In the first line we factor out $b_0$. In the second,
the weakly increasing indices specify which of $K$ geometric series
supplies each factor. We have $|t|,|U_j|<1/2$ for large $P$. Indeed,
the binomial theorem gives $|b_j|\le P^{O(1)}(d+1)^{j+1}$, so
$|b_0-a|\le2^{-9\ell}$. In particular $b_0^{-K}=1+o(1)$.

\para{The classical calculation}
Compute $(7/8)b_0^{-K}$ to $3P$ places by repeated squaring with
$O(\lambda)$ guard bits. The sum of the absolute real and imaginary
parts is below one, so we implement
this scalar as an average of $1,-1,i,-i$ by dyadic cutoffs. Split any
unused probability equally between $1$ and $-1$. To obtain $t$ to the
same precision, compute $\zeta$ to $3P+2\ell$ places before shifting. The $U_j$
have a common real denominator $D$ of $O((d+1)\ell)$ bits, obtained by
clearing the shifted denominators and multiplying by the conjugate of
the numerator of $b_0$. Write
\[
 U_j=\frac{D U_j}{2^{\lfloor\log D\rfloor}}\,
     \frac{2^{\lfloor\log D\rfloor}}{D}.
\]
The first factor is dyadic of modulus below one. Only the common second
factor needs a further $3P$-place approximation. The shift and this table
cost $O((d+1)^4\operatorname{poly}(\lambda))$ bit operations by ordinary
arithmetic. A constant number of long evaluations and divisions cost
$\soft(P)$ bit operations by fast arithmetic~\cite[Chap.~4]{bz}.

\para{The circuit}
After expanding each $\delta$ in Eq.~\eqref{eq:series}, group the terms
by the total degree $D'=j_1+\cdots+j_h$ in $t$. For each composition of
$D'$ there are at most $K^h$ choices of indices, so the discarded weight is at most
\[
 \sum_{D'>P/\ell}\sum_{h=1}^{D'}\binom{D'-1}{h-1}K^h 2^{-\ell D'}
 \le\sum_{D'>P/\ell}(2K)^{D'}2^{-\ell D'}=\rate .
\]
Here each $j_r\ge1$, so we choose $h-1$ cuts among $D'-1$ gaps.
Rounding the bounded factors costs $\rate$ as well, by replacing them
one at a time and summing the same geometric bound with a factor $O(D'2^{-3P})$.

Use a run of $j$ slots for $U_jt^j$. Every slot supplies $t$ and the
first also supplies the two factors of $U_j$. Specify $D'$, the run starts and the weakly
increasing indices. The run lengths determine the degrees.
For each dyadic factor
choose a real or imaginary part and a digit position $v$ in its absolute
value, starting with $v=0$ for the units digit. Require the digit to
be one and apply the corresponding signed power of $i$.
Read the $O(P)$-bit tables by Lemma~\ref{l:route}. In Eq.~\eqref{eq:budget} the exponent is
$B=\ell D'+\sum v$ and the $O(D')$ queries and all other choices fix
$w=O(D'\lambda^3)$ bits. Thus $B-w\ge3$ for nonconstant terms.
This implements $(7/8)(1-\delta)^{-K}$ at the batch cost, proving the lemma.
\end{proof}

\partproof{Recovering the discarded offset amplitude}{a:loss}
To remove $(1-\Delta)^{g-1}$ in Eq.~\eqref{eq:erase} we again use
Eq.~\eqref{eq:series}. We first express $\Delta$ itself as a sum of
small terms using only $q$-bit product phases.

\begin{lemma}\label{l:loss}
We can implement $(7/8)(1-\Delta)^{-(g-1)}$ as a zero block with error
$\rate$ at the batch cost, with $\soft(P)$ classical bit operations.
\end{lemma}
\begin{proof}
Put $H=M^{1/4}$. For a uniform signed frequency $k$ write $z=\e(k/M)$
and define
\[
 A(z)=\frac1H\sum_{b<H}z^b,\qquad
 C(z)=\frac1{H^2}\sum_{0\le b<j<H}z^b .
\]
On the discarded frequencies $|k|\ge W$, the geometric sum gives
$|A(z)|\le M/(2HW)=M^{-1/8}/2$. From $1-A(z)=H(1-z)C(z)$ we obtain
\begin{equation}\label{eq:loss}
\begin{aligned}
 \Delta
 &=\frac1W\E_k\id\{|k|\ge W\}\left|\frac{1-z^W}{1-z}\right|^2\\
 &=\frac{4H^2}{W}\E_k\id\{|k|\ge W\}
      \left|\frac{1-z^W}{2}\right|^2 \frac{|C(z)|^2}{|1-A(z)|^2}\\
 &=\frac{4H^2}{W}\sum_{a,b\ge0}\E_k\id\{|k|\ge W\}
      \left|\frac{1-z^W}{2}\right|^2|C(z)|^2 A(z)^a\overline{A(z)}^{\,b}.
\end{aligned}
\end{equation}
In the first line we use Eq.~\eqref{eq:tail}, taking the summand to be
zero off the discarded set. In the second we substitute the identity
above, obtained by summing $1-z^j$ for $j<H$. In the third we expand
both inverse factors in convergent geometric series.

We obtain $A(z)$ by choosing $b<H$ uniformly and applying $\e(kb/M)$.
For $C(z)$ choose $j<H$ independently and also require $b<j$.
For $(1-z^W)/2$ choose between $1$ and $-z^W$ with equal probability.
For conjugates negate the phase.

\para{Truncating the series}
In Eq.~\eqref{eq:series} each occurrence of $\Delta$ contributes
a pair $(a_i,b_i)$ from Eq.~\eqref{eq:loss}. For $h$ occurrences put
$D=\sum_{i=1}^h(1+a_i+b_i)$. A term has modulus at most
$(4H^2/W)^h(M^{-1/8}/2)^{D-h}\le M^{-D/8}$.

Give occurrence $i$ a run of $1+a_i+b_i$ slots. The first slot supplies
the numerator and both $C$ factors, the next $a_i$ supply $A$ and the
last $b_i$ supply $\overline A$. Each slot is therefore either a start
with one of $g-1$ indices or one of two continuations. The total weight
discarded beyond $P/q$ slots is at most
$\sum_{D>P/q}(g+1)^D M^{-D/8}=\rate$ since $q\ge1024\lambda$.

\para{Choosing a term}
Specify $D$ in $\lambda$ bits and the run starts by the tree of
Section~\ref{a:terms}. At each start specify the weakly increasing
index and $a_i$ in $\lambda$ bits each. The run length gives $b_i$,
which must be nonnegative. A prefix scan distributes the frequency
and the starting position to each slot in the run. In Eq.~\eqref{eq:budget},
\[
 B=(3q/8-2)h,\qquad w\le\lambda+4h\lambda,\qquad 3\le B-w\le P .
\]
Indeed $4H^2/W=2^{2-3q/8}$ and the draws inside each expectation
already carry their probabilities. The $O(P/q)$ product phases take
a constant number of batches by Section~\ref{a:fast}, with total error
$\rate$. The scans and comparisons have the same cost.
\end{proof}

\partproof{Lower bounds on the gate count and depth}{app:lower}
We allow arbitrarily many auxiliary qubits initialized to zero. For
the controlled QFT we fix the control to $\ket1$. We first bound the
number of gates needed to prepare just one output qubit accurately.

\para{A test on one qubit}
On input $\ket{2^{n-4}}$ the least significant output qubit should be
$\ket f=(\ket0+\e(1/16)\ket1)/\sqrt2$. Let $q$ be the probability of
observing $Q=I-\ket f\bra f$ on this qubit. The ideal probability is
zero, so $q\le\eps/2$.

We derive a lower bound on $q$ that also applies to the conditional
outputs in Section~\ref{app:tcount}. Write the joint output as
$\ket v/\sqrt p$, where $p=\braket{v|v}>0$. Since $\tan(\pi/8)=\sqrt2-1$,
\[
 A\deq X+(\sqrt2-1)Y=\sqrt D\,(I-2Q),\qquad D=4-2\sqrt2,\qquad
 a\deq\bra v A\ket v=\sqrt D\,p(1-2q).
\]
A prime denotes the substitution $\sqrt2\mapsto-\sqrt2$ in
$\mathbb Q(\sqrt2)$. Suppose that for an integer $k\ge0$,
\begin{equation}\label{eq:arithtest}
 (\sqrt2)^k p,\ (\sqrt2)^k a\in\Z[\sqrt2],\qquad (a')^2\le D'(p')^2 .
\end{equation}
Then, putting $z=2^k(Dp^2-a^2)$, we have
\begin{equation}\label{eq:shared}
\begin{aligned}
 q&\ge q(1-q)=\frac{Dp^2-a^2}{4Dp^2}\\
  &\ge\frac{(Dp^2-a^2)(D'(p')^2-(a')^2)}{4DD'p^2(p')^2}\\
  &=\frac{zz'}{32\cdot4^k p^2(p')^2}
   \ge\frac{1}{32\cdot4^k p^2(p')^2}.
\end{aligned}
\end{equation}
In the first line we substitute $a$. In the second we multiply by
$1-(a')^2/(D'(p')^2)\in[0,1]$ using Eq.~\eqref{eq:arithtest}.
In the last line $DD'=8$ and $zz'$ is a nonnegative integer since
$z\in\Z[\sqrt2]$. It cannot vanish, since $D=(a/p)^2$ would make
$DD'$ the square of a rational number.

\para{Counting gates}
For a circuit of $g$ gates over $\{H,T,\CNOT\}$ we have $p=1$.
After combining consecutive powers of $T$ as described below, let
$k$ count the odd powers that can affect our test. We obtain
\begin{equation}\label{eq:costlower}
 \frac\eps2\ \ge\ q\ \ge\ \frac{1}{32\cdot4^k}\ \ge\ 2^{n-g-6},
 \qquad g\ge \max\{n,n+\log(1/\eps)-5\}.
\end{equation}
For the second inequality we verify Eq.~\eqref{eq:arithtest} by propagating
$A$ backwards in the Pauli basis~\cite{gkmr}. Clifford gates, including
even powers of $T$, permute signed Pauli strings. An odd power fixes
$I,Z$ and maps $X,Y$ to combinations $(\pm X\pm Y)/\sqrt2$.
The input Pauli expectations are $0,\pm1$, giving the denominator bound.
Conjugating the coefficients replaces each odd power $T^j$ by $ZT^j$.
Thus $a'$ is the expectation of $A'=X-(\sqrt2+1)Y$ in a physical state,
so $|a'|\le\sqrt{D'}$.

For the last inequality, mark each Hadamard on its wire and each CNOT
on its target. On input $\ket{0^n}$ an unmarked output wire stays in
$\ket0$. Since the ideal output is $\ketp^{\otimes n}$, this would change
the probability of reading one by $1/2>\eps/2$. Thus we have $s\ge n$ marks.

Between marks, $T$ commutes with every gate on its wire, so we combine
all its powers. Before the first mark they give only a global phase on
basis inputs. After the last mark only those on the tested wire affect
$q$. Each odd power uses one of at most $s-n+1$ relevant intervals and
one of the $g-s$ original $T$ gates. Thus $2k\le(s-n+1)+(g-s)=g-n+1$,
proving Eq.~\eqref{eq:costlower}. With joint error $\eps/2$ we even
have $q\le\eps^2/4$, giving $g\ge n+2\log(1/\eps)-4$.

\para{Depth}
Propagating $A$ backwards through $j$ layers reaches at most $2^j$
wires. Counting just the $T$ gates we encounter in $d$ layers gives
$k\le\sum_{j=0}^{d-1}2^j=2^d-1$. Equation~\eqref{eq:shared} with $p=1$
then gives $\log(1/\eps)\le2k+4$.

\para{Arbitrary one- and two-qubit gates}
Set $m=\lfloor n/2\rfloor$. We adapt the argument of Cleve and
Watrous~\cite[Sec.~6]{cw} to every $\eps<1$.
On the three inputs $F_{2^n}\ket x$ with $x=0,1,2^m$, the ideal outputs
are $\ket{-x\bmod 2^n}$. Reading any of the $m$ least significant bits
and any of the remaining bits, in that order, gives $00,11,01$, respectively.

For $x=2^a$ the input phases in turns are $2^{a-j}$, $1\le j\le n$.
Keeping only $a<j\le a+6$ changes the vector by at most
$2\pi\sum_{l>6}2^{-l}<1/6$. The modified inputs differ on at most
twelve wires. If these wires influence fewer than $m$ outputs, we can
choose both bits outside their influence. Their common distribution must give
each of the three outcomes probability at least $1-\eps/2-1/6>1/3$,
a contradiction.

Each two-qubit gate adds at most one affected wire and each layer at
most doubles their number. Thus even with free single-qubit gates
we need at least $m-12$ two-qubit gates and $\log(m/12)$ layers.
This proves optimality for $\log(1/\eps)=O(n)$. Over $\{H,T,\CNOT\}$,
combining the two depth bounds gives $d\ge\log(n+\log(1/\eps))-O(1)$.\hfill$\square$

\partproof{Optimal expected \texorpdfstring{$T$}{T}-count}{app:tcount}
Clifford gates, auxiliary qubits in stabilizer states, Pauli measurements
and classical feedforward are free. We require almost sure termination
and count all $T$ and $T^\dagger$ gates, including discarded attempts.
For each input we average over the measurement outcomes and any
classical randomness, then take the worst case over inputs.

\begin{proof}[Proof of Theorem~\ref{thm:tcount}]
Theorem~\ref{thm:main} gives the upper bound on every run.
Let $\bar t$ be the expected $T$-count $t$ over the uniform input
$\ket x$, the measurement outcomes and the classical randomness. We show that
\begin{equation}\label{eq:expected}
 \log(1/\eps)\le12\bar t+4,\qquad n\le16\bar t+66 .
\end{equation}
For the precision bound we use the same angle $\pi/8$ at every accuracy.
Beverland et al.~\cite[Theorem~5.2]{bchk} give a lower bound for
a single-qubit unitary and Zhang et al.~\cite[Proposition~14]{ztk} for
a rotation through a dyadic fraction of a turn. In both results the
choice of unitary can depend on $\eps$.

\para{The output of one run}
For a pure stabilizer input, fix the classical randomness and a
terminating sequence of outcomes of positive conditional probability.
Measuring discarded qubits in the computational basis makes the conditional
output pure and leaves the average unchanged.
Up to normalization the output is
\begin{equation}\label{eq:stabilizer}
 \ket v=(I\otimes b^{\otimes t})\ket{\sigma},
 \qquad b=\bra0+\e(1/8)\bra1 ,
\end{equation}
where $\ket{\sigma}$ is a normalized stabilizer state on $n+t$ qubits.
Indeed, a CNOT onto a fresh zero followed by contraction with $b$ applies
$T$ to the control~\cite{bg}. For $T^\dagger$ use also the Clifford
$T^{-2}$. We can postpone all contractions to the end of the run.
The remaining operations preserve stabilizer states for fixed outcomes.
We use this representation only to describe the output and average with
the original probabilities.

\para{Dependence on the precision}
We apply the one-qubit test to half the inputs. For odd $x$, qubit
$n-4$ (numbering from zero on the right) has phase angle $\pi x/8$. Since $x\equiv\pm1\bmod4$,
applying $X$ if needed and a power of $T^2$ takes the ideal qubit to
$\ket f$ of Section~\ref{app:lower}, up to a global phase. With $q$ the probability of failing this test,
\begin{equation}\label{eq:tcost}
 \eps/2\ \ge\ \E[q\mid x]\ \ge\ \tfrac1{32}\E[2^{-6t}\mid x]
 \ \ge\ \tfrac1{32}\,2^{-6\E[t\mid x]} .
\end{equation}
The first inequality follows from the diamond-norm guarantee.
For the second, use Eq.~\eqref{eq:shared} with $k=t$ and the vector
in Eq.~\eqref{eq:stabilizer}, including the final Clifford. Expanding $b^\dagger b=I+(X-Y)/\sqrt2$ gives the denominators in
Eq.~\eqref{eq:arithtest}. Conjugation replaces $b$ by
$\bra0-\e(1/8)\bra1$ and $A$ by $A'$. Both bras have norm $\sqrt2$, so $p=\braket{v|v}$ and its conjugate
$p'$ are at most $2^t$, and $|a'|\le\sqrt{D'}p'$. Thus
$4^t p^2(p')^2\le2^{6t}$ in Eq.~\eqref{eq:shared}.
The last inequality follows by convexity of $2^{-6t}$. Taking logarithms
and averaging over odd $x$ gives $\log(1/\eps)\le6\E[t\mid x\text{ odd}]+4
\le12\bar t+4$.

\para{Dependence on the number of qubits}
Write $r_P(\psi)=\bra\psi P\ket\psi$ for the expectation of a Pauli string
$P\in\{I,X,Y,Z\}^{\otimes n}$ on $\ket\psi=\ket v/\|v\|$.
The set $L=\{P:r_P(\psi)\ne0\}$ has size at most $2^{n+t}$.
Indeed, expanding $P\otimes(b^\dagger b)^{\otimes t}$ in the Pauli basis
gives at least one $Q$ with $r_{P\otimes Q}(\sigma)\ne0$ for every
$P\in L$. There are exactly $2^{n+t}$ such pairs since the Pauli
expectations of $\ket\sigma$ are $0,\pm1$ and their squares sum to
$2^{n+t}$ by orthogonality.

Let $N=2^n$, $\ket{\phi_x}=F_N\ket x$ and $f_x=|\braket{\phi_x|\psi}|^2$.
The ideal output is a product of qubits with phase angles
$\theta_j=2\pi x2^j/N$, starting at the least significant bit $j=0$.
Put $s_x=\sum_{j=0}^{n-1}(1-\cos(4\theta_j))/8$. Using the fourth
moment of the Pauli expectations~\cite{loh}, we find
\begin{equation}\label{eq:fourth}
\begin{aligned}
 f_x^4
 &=\left(\frac1N\sum_{P\in L}r_P(\psi)r_P(\phi_x)\right)^4\\
 &\le\left(\frac1N\sum_{P\in L}r_P(\phi_x)^2\right)^2\\
 &\le\frac{2^t}{N}\sum_P r_P(\phi_x)^4\\
 &=2^t\prod_{j=0}^{n-1}\frac{1+\cos^4\theta_j+\sin^4\theta_j}{2}
 \le 2^t e^{-s_x}.
\end{aligned}
\end{equation}
In the first line we expand both states in the Pauli basis.
In the next two lines we apply Cauchy--Schwarz, first using
$\sum_P r_P(\psi)^2=N$ and then $|L|\le N2^t$. In the last line the
sum factors over qubits. Each factor is $1-(1-\cos(4\theta_j))/8$,
so the bound follows from $1-u\le e^{-u}$.

Averaging over the inputs and runs now gives
\[
 \frac{n-2}{16}=\tfrac12\E_x s_x
 \le\E[s_x f_x]\le\E[t f_x+4(1-f_x)]\le\bar t+4 .
\]
Indeed, $\cos(4\theta_j)$ averages to zero for $j<n-2$ and equals one
otherwise. The first inequality uses $\E[f_x\mid x]\ge1-\eps/2$,
the probability of projecting onto the ideal output. For the second,
Eq.~\eqref{eq:fourth} gives
$f_x(1+(s_x-t)/4)\le f_x e^{(s_x-t)/4}\le1$. The last uses $0\le f_x\le1$. This proves Eq.~\eqref{eq:expected}.

\para{Small inputs}
To absorb the constants in Eq.~\eqref{eq:expected} we need a positive
lower bound on $\bar t$ for every $\eps<1$. For $n\ge67$ we already have
$\bar t\ge1/16$. For $4\le n\le66$ we exhibit a stabilizer input on
which the probability $\delta$ of using at least one $T$ or $T^\dagger$
exceeds $3/128$. This probability is linear in the input state.
Averaging over any orthonormal basis gives the maximally mixed state,
so choosing a basis containing our input yields $\bar t\ge2^{-n}\delta$.

Prepare the four most significant qubits in
$\ket u=\tfrac14\sum_{x<16}(-1)^{x_2x_1+x_3x_0+x_3x_1}\ket x$,
where $x=\sum_{j=0}^3 2^jx_j$, using three controlled $Z$ gates on
$\ketp^{\otimes4}$. Set the remaining qubits to zero. The ideal output is
$\ketp^{\otimes(n-4)}\otimes\ket\phi$ with $\ket\phi=F_{16}\ket u$.
Projecting onto this output gives
\[
 1/2<1-\eps/2\le\Pr[\text{ideal output}]
 \le \delta+\max_h|\braket{\phi|h}|^2\le\delta+61/128 ,
\]
where $\ket h$ ranges over pure four-qubit stabilizer states. Indeed,
on a run with $t=0$, projecting the first $n-4$ output qubits onto
$\ketp^{\otimes(n-4)}$ either fails or leaves a stabilizer state.

For the last inequality, expand in the Pauli basis as in Eq.~\eqref{eq:fourth},
\[
 |\braket{\phi|h}|^2\le\frac1{16}\sum_{P:r_P(h)\ne0}|r_P(\phi)|
 \le\frac{1+8/2+7\cdot3/8}{16}=\frac{61}{128}.
\]
The $16$ Paulis in the sum commute, since they stabilize $\ket h$
up to signs. Apart from the identity, the only
ones with $|r_P(\phi)|>3/8$ are the following eight anticommuting pairs.
At most one from each pair can occur, each contributing at most $1/2$.
\[
 \begin{array}{cccc}
 (IZZX,XIZZ)&(ZZXZ,IXIZ)&(IZYY,XZIX)&(IYIZ,XXIZ)\\
 (XIZI,XIXI)&(XIXZ,XZXX)&(YIXZ,XYIZ)&(YXXI,YYXI)
 \end{array}
\]
To check the list, write $P=X^aZ^b$ up to phase with four-bit masks
$a,b$ in decreasing order of significance. For $\phi_y=\braket{y|\phi}$,
evaluate $|\sum_{y<16}(-1)^{b\cdot y}\overline{\phi_{y\oplus a}}\phi_y|$
for $0\le a,b<16$ using Eq.~\eqref{eq:qft}. The listed absolute values
are $1/2$, $(2\sqrt2+\sqrt{4-2\sqrt2})/8$ and $(2+\sqrt2)/8$ with
multiplicities $6,8,2$, respectively.

Thus $\delta>3/128$, giving $\bar t>2^{-66}\cdot3/128$ in the remaining
cases. Together with Eq.~\eqref{eq:expected} this proves
$\bar t=\Omega(n+\log(1/\eps))$.
\end{proof}

\end{document}